\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{enumitem,microtype,mathrsfs,needspace}
\usepackage{etoolbox}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{The leading constant in Manin's conjecture}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={The leading constant in Manin's conjecture for a terminal Fano fivefold with transcendental Brauer group},pdfsubject={Rational points, transcendental Brauer groups and adelic equidistribution},pdfauthor={Yangcheng Li},pdfkeywords={Manin conjecture; transcendental Brauer group; terminal Fano fivefold; rational points; thin sets; adelic equidistribution}}
\hypersetup{bookmarksnumbered=true}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\R}{\mathbb R}\newcommand{\F}{\mathbb F}\newcommand{\A}{\mathbb A}\newcommand{\Pp}{\mathbb P}\newcommand{\Br}{\operatorname{Br}}\newcommand{\Pic}{\operatorname{Pic}}\newcommand{\Eff}{\operatorname{Eff}}\newcommand{\supp}{\operatorname{supp}}\newcommand{\rank}{\operatorname{rank}}\newcommand{\sm}{\mathrm{sm}}\newcommand{\one}{\mathbf 1}\newcommand{\dd}{\,\mathrm d}

\allowdisplaybreaks[2]
\AtBeginEnvironment{lemma}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{5\baselineskip}}
\begin{document}
\title{The Leading Constant in Manin's Conjecture for a Terminal Fano Fivefold with Transcendental Brauer Group}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
We construct a rational terminal Gorenstein Fano fivefold $X$ over $\Q$ as a small crepant contraction of a quadric bundle over $\Pp^2$.
Its smooth locus $U$ is geometrically simply connected, with split Picard group of rank two and $\Br U/\Br\Q\simeq\Br U_{\overline\Q}\simeq\Z/2$.
For the natural anticanonical height $H_0$ we prove that, after removing an explicit thin set and any further fixed thin set, the number of rational points of height at most $B$ is asymptotic to
\[
 \frac29\,\tau_{H_0}\bigl(U(\A_\Q)^{\Br}\bigr) B\log B.
\]
This gives an example for Question~1.8 of Chan, Koymans, Rome and Santens with a specified thin exceptional set.
The coefficient is twice the Batyrev--Tschinkel coefficient computed using the adelic closure, in agreement with the proposed correction by the full Brauer group. A quadratic character average yields the factor of two. We control fibres of small relative height by a norm restriction and account for overlapping lattice parametrizations by estimating their first moment. We also prove equidistribution in the restricted adelic topology, determine the logarithmic height distribution and extend the count to continuous adelic metrics under a compactness hypothesis.
\end{abstract}


\section{Introduction and main results}\label{sec:main-fivefold}
The leading constant in Manin's conjecture reflects both the adelic distribution of rational points and the contribution of thin accumulating sets. Peyre's formulation \cite{Peyre} for smooth Fano varieties incorporates the algebraic Brauer group through a cohomological factor.
For singular varieties, the extension by Batyrev and Tschinkel \cite{BT} raises the question of how transcendental Brauer classes on the smooth locus enter the leading constant.

Chan, Koymans, Rome and Santens \cite[Theorem 1.3 and Corollary 1.4]{CKRS}, building on \cite{CKR}, obtained strict lower bounds contradicting the predicted coefficient.
They asked whether the order of the full Brauer group modulo constants gives the correct cohomological factor \cite[Question 1.6]{CKRS}.
Their Question~1.8 asks for an example over $\Q$ admitting an asymptotic formula in the presence of a nontrivial transcendental Brauer group on a geometrically simply connected smooth locus. We give such a formula on a fixed terminal Fano fivefold, with the thin exceptional set specified below. In particular, we obtain a matching upper bound even when the height available on a fibre stays bounded.

The most closely related height counts on smooth quadric bundles are due to Browning and Heath-Brown \cite{BHBbundle} and Bonolis, Browning and Huang \cite{BBH}. In our example the smooth locus has a geometric Brauer class of order two.
The two terms of the same order in our character average detect precisely the parity imposed by this class.
For related perspectives see Okamura \cite{Okamura} on rational curves on Artin--Mumford double solids, Loughran and Santens \cite{LSstacks} on the leading constant for number fields, and Lehmann, Sengupta and Tanimoto \cite{LST} on the geometry of exceptional sets.

\subsection{The counting problem}
Let $V$ be a terminal Gorenstein Fano variety over $\Q$, and write $U=V^{\sm}$.
For a thin set $\Omega\subset V(\Q)$ and an anticanonical height $H$, set
\[
 N_{V\setminus\Omega,H}(B)=\#\{P\in V(\Q)\setminus\Omega:H(P)\le B\}.
\]
A thin set means a subset of a finite union of proper closed loci and images of dominant generically finite morphisms of degree at least two from integral varieties without a rational section.
Write $\Br_1 U=\ker(\Br U\to\Br U_{\overline\Q})$, and identify $\Br\Q$ with its image when it is injective.
Following the Tamagawa-measure framework of \cite{Peyre,BT,CLT} (see also \cite[Section 3]{CKRS}), we use $\tau_H^{\Br}$ for the restriction of the canonical measure $\tau_H$ to the Brauer--Manin set (extended by zero when necessary), and put
\[
 \mathcal T_{\Br}=\tau_{H_0}(U(\A_\Q)^{\Br}),\qquad
 \mathcal T_{\rm all}=\tau_{H_0}(U(\A_\Q)).
\]
All limits involving auxiliary local cutoffs or thin sets are taken with those data fixed unless uniformity is expressly stated. In the convention of \cite[Conjecture 1.1]{CKRS}, the Batyrev--Tschinkel prediction \cite{BT} has leading coefficient
\begin{equation}\label{eq:BT}
 \frac{\alpha(U)}{(\rho-1)!}\,\#H^1(\Q,\Pic(U_{\overline\Q}))\,\tau_H(\overline{U(\Q)}),
\end{equation}
where $\rho=\rank\Pic(U_{\overline\Q})^{\operatorname{Gal}(\overline\Q/\Q)}$ and the closure is taken in the restricted adelic space.
The convention for $\alpha$ is the Laplace integral over the dual effective cone, without a factorial.
The proposed correction in \cite[Question 1.6]{CKRS} replaces the cohomological factor by $\#(\Br U/\Br\Q)$. It is this correction, rather than the general disproof of the old prediction, that the explicit asymptotic below addresses.

\subsection{The model and main results}
Let $Y$ be the quadric bundle over $\Pp^2$ in the projective bundle of lines in $\mathcal O(1)^3\oplus\mathcal O^2$ with equation
\[
 ax^2+cy^2+bz^2=abcw_1w_2.
\]
The nine sections $x,y,z,aw_1,bw_1,cw_1,aw_2,bw_2,cw_2$ define a small crepant contraction onto $X=X_5\subset\Pp^8$ (Section~\ref{sec:geometry}).
Let $H_0$ be the cube of the primitive maximum height in this embedding.
Let $\Theta_5$ consist of the degenerate base locus, the zero split-coordinate product (including the contracted plane), and the image on the nonzero open of the quadratic cover adjoining $\sqrt{-w_2/w_1}$.

\begin{theorem}[Geometry of the model]\label{thm:geometry-main}
The fivefold $X$ is rational, terminal Gorenstein and Fano, with $\mathcal O_X(-K_X)\simeq\mathcal O_X(3)$.
For $U=X^{\sm}$ one has
\[
 \Pic(U_{\overline\Q})\cong\Z^2,\qquad
 \Br U/\Br\Q\cong\Br U_{\overline\Q}\cong\Z/2,
 \qquad\pi_1^{\rm et}(U_{\overline\Q})=1.
\]
The Picard action is trivial, $\alpha(U)=1/9$, and $\Theta_5$ is thin.
The set $X(\Q)$ is not thin.
\end{theorem}

\begin{theorem}[Anticanonical-height asymptotic]\label{thm:main}
Let $X,U,H_0$ and $\Theta_5$ be as above.
For every fixed thin set $\Omega\subset X(\Q)$ one has
\begin{equation}\label{eq:mainformula}
 N_{X\setminus(\Theta_5\cup\Omega),H_0}(B)
 =\frac29\tau_{H_0}(U(\A_\Q)^{\Br})B\log B+o(B\log B).
\end{equation}
The mass on the right is finite and positive.
\end{theorem}

\begin{theorem}[Adelic distribution and metric variation]\label{thm:distribution-main}
For every fixed thin set $\Omega\subset X(\Q)$ the finite measures
\[
 \frac{1}{B\log B}
 \sum_{\substack{P\in X(\Q)\setminus(\Theta_5\cup\Omega)\\H_0(P)\le B}}\delta_P
 \ \Longrightarrow\ \frac29\tau_{H_0}^{\Br}
\]
converge weakly on the restricted adelic space $U(\A_\Q)$. Moreover,
\[
 \overline{U(\Q)\setminus\Omega}^{\,\mathrm{res}}=U(\A_\Q)^{\Br}.
\]
The counting and distribution formulas hold also for a fixed continuous adelic anticanonical height $H$ for which the ratio of the two adelic metrics, expressed as the height ratio $r=H/H_0$, defines a strictly positive continuous function on $\prod_v X(\Q_v)$.
Here $r$ is the product of the local height ratios, and the limiting measure with normalization $1/(B\log B)$ is $\frac29\tau_H^{\Br}$.
\end{theorem}

\begin{corollary}[Failure of the original coefficient]\label{cor:all-thin-main}
For the natural height, the coefficient in \eqref{eq:BT} is $\mathcal T_{\Br}/9$, whereas the coefficient in \eqref{eq:mainformula} is $2\mathcal T_{\Br}/9$.
More strongly, for every thin set $\Omega\subset X(\Q)$,
\[
 \liminf_{B\to\infty}\frac{N_{X\setminus\Omega,H_0}(B)}{B\log B}
 \ge\frac29\mathcal T_{\Br}>\frac19\mathcal T_{\Br}.
\]
Consequently no thin deletion restores the original closure-based prediction for this height.
The analogous statement holds for the metrics of Theorem~\ref{thm:distribution-main}, with their own Brauer--Manin masses.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:geometry-main} gives $\alpha(U)=1/9$, $\rho=2$ and $\#H^1(\Q,\Pic(U_{\overline\Q}))=1$. Theorem~\ref{thm:distribution-main} identifies the closure and its mass.
The inequality follows from $N_{X\setminus\Omega,H_0}(B)\ge N_{X\setminus(\Theta_5\cup\Omega),H_0}(B)$ and Theorem~\ref{thm:main}.
The metric variant follows in the same way.
\end{proof}

Thus the correction factor in Question~1.6 of \cite{CKRS} agrees exactly with $\#(\Br U/\Br\Q)=2$ on this model.
The comparison concerns the closure-based constant, not the full unconditioned adelic volume. We also obtain a uniform logarithmic base-height law on $[0,1/3]$, its complementary relative-height law and fixed quaternion-class distributions (Sections~\ref{sec:comparison} and~\ref{sec:restricted}).

The square-image deletion has a specific role in the estimates. In the rationally split ternary norm space, a matrix parametrization gives $F_t=ik-j^2$.
The locus $k=0$ then forces $-w_2/w_1=(j/w_1)^2$ whenever $w_1w_2\ne0$. In the anisotropic rank-one case, $w_1w_2=nu^2$ and the deletion makes $-n$ nonsquare, so that a nonprincipal quadratic character can be used.
These are the two places where the square exclusion enters the upper bound. We prove thinness of this locus; we do not claim in this paper a separate asymptotic for the deleted points or a minimality theorem for the deletion.

\subsection{Strategy of the proof}
The proof separates the arithmetic count from the construction and normalization of the model.
Section~\ref{sec:geometry} computes the singularity type, Cox ring, Picard and Brauer groups, geometric fundamental group and exact height. Section~\ref{sec:local} constructs norm-integral lattices at all primes, including arbitrary valuations and the dyadic prime, with a summable majorant for the bad local strata. Section~\ref{sec:lattices} controls the real angular boundary and the split cusp, and reduces bounded-shape lattices to finitely many integral quadratic forms.

Section~\ref{sec:arithmetic} supplies a six-factor reciprocity mean for the base variables.
Its two coherent phases account for the factor of two. A separate norm-restricted mean controls the anisotropic rank-one contribution; together with the lattice bounds this gives actual-point upper integrability over the whole height range. Section~\ref{sec:central} uses fixed-family quadric counting on controlled lattices (called parents). A simple split prime gives two root parents whose intersection can cause both duplicate and imprimitive incidences.
The exact local masses of these overlaps are computed there. Section~\ref{sec:comparison} matches the upper and lower coefficients by finite parity, a one-sided first-moment estimate for these overlaps, and thin-cover avoidance. Section~\ref{sec:restricted} bounds the actual number of points with large-prime failures of smooth integrality.
This last step is needed to upgrade compact-projective convergence to convergence in the restricted adelic topology.

Theorem~\ref{thm:geometry-main} is proved in Section~\ref{sec:geometry}, the scalar asymptotic in Section~\ref{sec:comparison}, and the restricted distribution in Section~\ref{sec:restricted}.
The closure statement also admits a direct proof using the fixed-cell character mean and a rational fibre chart.
The analytic inputs are the bilinear Jacobi symbol estimate of Friedlander and Iwaniec \cite[Lemma 2]{FI16}, Comtat's uniform bound away from rational lines \cite[Theorem 1.2]{Comtat36}, and the congruence count of Browning and Loughran \cite[Theorem 4.1]{BL33}. We use the latter only after reduction to a finite family of forms.

\section{The geometry and anticanonical height of the fivefold}\label{sec:geometry}
Let $Y$ be the hypersurface in the bundle of lines in $\mathcal O(1)^3\oplus\mathcal O^2$ over $\Pp^2$, with base coordinates $[a:b:c]$ and fibre coordinates $[x:y:z:w_1:w_2]$, defined by
\begin{equation}\label{eq:Y}
 ax^2+cy^2+bz^2=abcw_1w_2.
\end{equation}
The morphism is given by the nine sections
\begin{equation}\label{eq:map}
 x,y,z,\quad aw_1,bw_1,cw_1,\quad aw_2,bw_2,cw_2.
\end{equation}
Write $U_0=(u_a,u_b,u_c)^{\mathsf T}$ and $V_0=(v_a,v_b,v_c)^{\mathsf T}$ for the last two columns of coordinates in $\Pp^8$.
Define $X=X_5$ by the three minors of $(U_0,V_0)$ and the two cubics
\begin{equation}\label{eq:model}
 \begin{split}
 (x^2-u_bv_c)u_a+z^2u_b+y^2u_c&=0,\\
 (x^2-u_bv_c)v_a+z^2v_b+y^2v_c&=0.
 \end{split}
\end{equation}
On the rank-one scheme the product term may be assigned to another row using the complementary indices. We write $D=abc$, $t=(a,b,c)$, and, for primitive integer representatives,
\[
 T=\max_i |t_i|,\quad R=\max(|x|/T,|y|/T,|z|/T,|w_1|,|w_2|).
\]
We call a rational point \emph{admissible} if it lies in $U(\Q)\setminus\Theta_5$, equivalently if $abcw_1w_2\ne0$ and $-w_2/w_1\notin\Q^2$ in the uncontracted chart.
This term will refer only to the specified counting open with its square-image deletion.
\subsection{The contraction and terminal singularities}
Throughout the geometric argument the ground field $k$ has characteristic zero.
Statements about geometric invariants are obtained by taking $k=\overline\Q$.
Let $Y$ be the hypersurface \eqref{eq:Y} in the bundle of lines in $\mathcal O(1)^3\oplus\mathcal O^2$ over $\Pp^2_k$.
Let $H_b,L$ denote the pullback base hyperplane and the tautological dual class.
Every fibre has dimension three, including the three fibres above coordinate intersections, since the polynomial in the fibre coordinates never vanishes identically.
The generic fibre is a smooth quadric, rational because the variable $w_2$ can be eliminated on $w_1\ne0$.
Flatness can also be seen directly from the relative hypersurface sequence: each fibre equation is a nonzerodivisor in the projective bundle.
The only possible irreducible component dominating the base is the closure of this generic fibre, and the dimension of fibres excludes a component over any proper base stratum.
The hypersurface is therefore integral and Cohen--Macaulay.
Over the generic point of each base divisor its fibre is either a smooth quadric or a reduced rank-two quadric; the intersection of the two geometric hyperplanes is a proper closed subset of the latter fibre.
This proves regularity in codimension one and hence normality.
These arguments apply also after algebraic closure.

The nine sections \eqref{eq:map} define a morphism $Y\to\Pp^8$.
The scheme described by the rank-one matrix and two cubics \eqref{eq:model} is its normal image: away from $U_0=V_0=0$, one can normalize a nonzero entry in either column to one, solve the minors, and recover the original projective-bundle chart. At a point of the plane $S_0=\{U_0=V_0=0\}$ use a nonzero ternary coordinate, say $x=1$.
Since $1-u_bv_c$ is a unit there, the two cubic equations eliminate $u_a,v_a$ and the remaining equation is $u_bv_c-u_cv_b=0$, with $y,z$ free. In the other charts the same calculation uses the other row, permissible modulo the minors.
Thus these local rings are ordinary threefold nodes times a smooth two-dimensional factor.
Normality and integrality follow from these charts and the already normal irreducible open away from the plane. We denote this image by $X$; it is the $X_5$ defined in \eqref{eq:model}.
The inverse image of a point of $S_0$ is the line $ax^2+bz^2+cy^2=0$ in the base, and all these fibres have dimension one.
The exceptional locus has dimension three, so this is a small birational morphism. It is an isomorphism away from the exceptional locus $Z=\{w_1=w_2=0\}$ and its image $S_0$. In particular no point on $S_0$ is smooth. If $H=\mathcal O_X(1)$, then $f^*H=H_b+L$.

\begin{lemma}[Elementary terminal charts]\label{lem:terminal}
The hypersurface $Y$ and its contracted image $X$ are terminal Gorenstein. At the double coordinate degenerations, terminality can be proved by ordinary blowups, without the general Newton-polyhedron resolution theorem.
\end{lemma}
\begin{proof}
We work geometrically. We first record a useful chart. A hypersurface $uv=t_1\cdots t_r$, where the $t_i$ are independent regular parameters, is terminal.
Indeed blowing up the ideal $(u,t_1)$ has the two charts $u'v=t_2\cdots t_r$ and $v=t_1't_2\cdots t_r$.
This morphism is small: it is an isomorphism off $u=v=t_1=0$, $\prod_{i>1}t_i=0$, whose codimension in the hypersurface is at least three, and all its fibres have dimension at most one. It is crepant by adjunction and smallness.
Iteration gives a smooth small resolution, hence terminality.
The case $r=1$ is smooth, and unit factors can be absorbed into a parameter.
This argument is local and remains valid after adjoining smooth parameters or passing to an \'etale neighborhood.

If all base coordinates are nonzero the projection of $Y$ is smooth. At a single degeneration, after adjoining a square root of the splitting unit the equation near the relative vertex is $uv=a(x^2-bc w_1w_2)$ up to units and signs.
The parenthesis is either a unit or a regular parameter in the fibre chart, because the projective quadric in $(x,w_1,w_2)$ is smooth.
Thus the chart is smooth or has the preceding small resolution for $r=2$.

At a double degeneration choose, for example, $c=1$. If $x$ or $z$ is nonzero the base derivative makes the total space smooth.
Otherwise at the point $a=b=x=y=z=0$ some $w_i$ is nonzero. In the chart with that coordinate one, the other split coordinate is a regular parameter $t$, and the equation is
\begin{equation}\label{eq:double}
 y^2+ax^2+bz^2-abt=0.
\end{equation}
This also covers points with $t$ a unit: we do not need to replace it by a constant.
Blow up the smooth ambient center $a=b=x=y=z=0$, of codimension five.
The defining equation has order two along this center.
Adjunction gives discrepancy $5-1-2=2$ on the exceptional divisor restricted to the strict transform.
All the following charts refer to that strict transform.
Its normality follows from integrality and the Jacobian criterion in the displayed charts (in particular it is regular at the generic points of the exceptional divisor).

In the $a$-chart, substitute $b=aB$, $x=aX_1$, $z=aZ_1$, $y=aY_1$.
The equation becomes $Y_1^2+aX_1^2-B(t-aZ_1^2)=0$.
The coordinate change $U=t-aZ_1^2$ gives $BU=Y_1^2+aX_1^2$.
Blow up the ambient center $B=U=Y_1=X_1=0$ (codimension four and order two).
This has discrepancy one.
The $B$ and $U$ charts solve linearly for the other variable; the $X_1$ chart has equation $BU=Y^2+a$, and the $Y_1$ chart has equation $BU=1+aX^2$.
Both are smooth: in the last equation, a vanishing derivative in $B,U$ would require $X\ne0$, so the derivative in $a$ is nonzero.
Thus the $a$-chart is terminal; the $b$-chart is symmetric. In the original blowup's $y$-chart the exceptional equation is $1-ABt=0$, and its derivative in $t$ is nonzero.
That chart is smooth near its exceptional divisor.

In the $x$-chart of the original blowup, substitute $a=xA,b=xB,z=xZ_1,y=xY_1$.
Dividing by $x^2$ gives
\[
 Y_1^2+x(A+BZ_1^2)-ABt=0.
\]
With the invertible polynomial changes $U=A+BZ_1^2$, $V=x-Bt$, this is
\begin{equation}\label{eq:chart}
 UV+Y_1^2+B^2Z_1^2t=0.
\end{equation}
Blow up the ambient center $U=Y_1=B=0$. It is contained in the hypersurface and has codimension three and order one; its discrepancy is one. In the $U$-chart the equation solves for $V$. In the $Y_1$-chart the equation is $uV+Y_1(1+b^2Z_1^2t)=0$. At a zero of the parenthesis its derivative with respect to $t$ is nonzero, so this chart is smooth or of the form $uv=t_1t_2$. In the $B$-chart the equation is
\[
 uV+B(y^2+Z_1^2t)=0.
\]
Off $u=y=Z_1=0$ it is smooth or of the form $uv=B s$, where $s=y^2+Z_1^2t$ is a regular parameter at a zero with $Z_1\ne0$ (the derivative in $t$ is nonzero).
Indeed singularity would require $u=V=0$, $s=0$, and if $Z_1=0$ then $y=0$.
Blow up the ambient center $u=y=Z_1=0$, of codimension three and order one, again with discrepancy one.
The $u$-chart is smooth; the $y$ and $Z_1$ charts have respectively equations
\[
 u'V+B y(1+z'^2t)=0,\qquad u'V+B Z_1(y'^2+t)=0.
\]
The indicated last factors are units or independent regular parameters at their zeros.
Thus the final charts are precisely smooth charts or the small-resolution charts $uv=t_1\cdots t_r$ with $r\le3$.
This establishes terminality of \eqref{eq:chart}; the original $z$-chart is symmetric.
The strict transforms in these computations are normal, being integral hypersurfaces with singular loci of codimension at least two, as is also seen directly from the displayed equations. At each ordinary blowup the discrepancy coefficient is positive by the ambient codimension and order computation.
Pulling these effective exceptional divisors back on a resolution preserves effectiveness; the last charts are terminal.
Consequently every exceptional divisor over the original chart has positive discrepancy.
This proves the assertion for \eqref{eq:double}, including the locus $t=0$.

The charts exhaust all points of $Y$.
Adjunction in the projective bundle gives $-K_Y=3(H_b+L)$.
The morphism to $X$ is small, and the canonical divisor identity pushes down to $-K_X\sim3H$.
The normal target is locally a hypersurface both off the plane and in the node charts on the plane, so it is Gorenstein independently of the divisor computation.
Since the pullback of its canonical divisor agrees with that of $Y$ (there are no exceptional divisors), the morphism is crepant; the terminality just proved therefore implies terminality of $X$.
The class $H$ is ample, so $X$ is Fano of dimension five.
\end{proof}

\subsection{A factorial Cox ring and the characteristic-space torsor}
\begin{theorem}[Explicit Cox ring and class group]\label{thm:cox}
Let $U=X^{\sm}$.
The two classes $H_b,L$ on $U$ are a basis of $\Pic(U)$ over $k$, and also after algebraic closure.
More explicitly its Cox ring, with this basis and the indicated linearizations, is the factorial bigraded ring
\begin{equation}\label{eq:cox}
 \mathcal R=k[a,b,c,x,y,z,w_1,w_2]/(ax^2+cy^2+bz^2-abcw_1w_2),
\end{equation}
where $\deg(a,b,c)=(1,0)$, $\deg(x,y,z)=(1,1)$ and $\deg(w_1,w_2)=(0,1)$.
There is an explicit universal torsor over $U$, namely the open subset of $\operatorname{Spec}\mathcal R$ mapping to the smooth locus off the contracted plane, with nonzero base triple and nonzero split pair, under the action
\begin{equation}\label{eq:torus}
 (s,r):(a,b,c;x,y,z;w_1,w_2)\mapsto(s(a,b,c);sr(x,y,z);r(w_1,w_2)).
\end{equation}
In particular,
\[
 \operatorname{Cl}(X)=\Pic(U)=\Z H_b\oplus\Z L,\quad
 \Eff(U)=\R_{\ge0}H_b+\R_{\ge0}L,\quad
 \Pic(X)=\Z H,\quad \alpha(U)=\tfrac19.
\]
The same assertions hold geometrically, with trivial Galois action when $k=\Q$. In particular $X$ is not $\Q$-factorial, although it is terminal Gorenstein.
The torsor calculation also determines the effective cone directly.
\end{theorem}
\begin{proof}
First, the polynomial in \eqref{eq:cox} is irreducible: it is linear in $w_2$, and its coefficient $abcw_1$ and constant term have no common prime factor in the remaining polynomial ring.
Thus $\mathcal R$ is an integral domain.
Each of $a,b,c,w_1$ is a prime element of this domain.
For example modulo $a$ the relation is $cy^2+bz^2=0$, which is irreducible as a primitive linear polynomial in $c$ (the coefficients $y^2,bz^2$ are coprime).
The cases $b,c$ are the same after permutation.
Modulo $w_1$ the relation is $ax^2+cy^2+bz^2=0$, irreducible as a primitive linear polynomial in $a$.
Localizing at the four prime elements $a,b,c,w_1$ eliminates $w_2$ and gives a Laurent polynomial ring in $a,b,c,w_1$ with polynomial variables $x,y,z$. Nagata's factoriality criterion now proves that $\mathcal R$ is a UFD, hence normal.
This proof is valid over $k$ and $\overline k$ and does not presume factoriality of the projective model.

Put $\mathcal V=\operatorname{Spec}\mathcal R$. On the open with nonzero base and nonzero fibre vector the action \eqref{eq:torus} realizes the projective bundle and its hypersurface quotient: choose a nonzero base coordinate and trivialize it to one, then choose a nonzero fibre coordinate in that trivialization and normalize it to one.
These give explicit Zariski local sections of the quotient.
The action on this open is free and its quotient is $Y$.
Restrict to the inverse image $\mathcal T$ of $Y^{\sm}\setminus Z=U$.
The complement of $\mathcal T$ in $\mathcal V$ has codimension at least two: the base-zero locus has dimension five in dimension seven, the fibre-zero locus has dimension three, the zero-split-pair locus is a hypersurface in six variables of dimension five, and the inverse image of the singular locus of the normal $Y$ has codimension at least two on the torsor open.
The quotient $\mathcal T\to U$ is a Zariski locally trivial $\mathbb G_m^2$-torsor.
The codimension bound and normality imply $\Gamma(\mathcal T,\mathcal O)=\mathcal R$; factoriality gives $\Pic(\mathcal T)=0$ (the torsor over $U$ is smooth).
Also $\mathcal R^*=k^*$, since it has a connected positive total grading (sum of the two indicated degrees).

For clarity, descent computes $\Pic(U)$ directly.
Every line bundle becomes trivial on $\mathcal T$. A descent datum on a trivialized line is a unit on $\mathcal T\times\mathbb G_m^2$, satisfying the multiplicative cocycle identity.
The ring of its regular functions is $\mathcal R[s^{\pm1},r^{\pm1}]$ by the same codimension-two extension.
Its units are exactly $c s^i r^j$, $c\in k^*$, $i,j\in\Z$; the identity element of the cocycle forces $c=1$.
Changing the trivialization multiplies by a constant and does not change $(i,j)$.
Conversely every character gives such a descent datum.
Thus the character group is precisely $\Pic(U)$, with basis fixed by the base sections $a,b,c$ and fibre sections $w_i$.
This proves the universal-torsor assertion: the type homomorphism from characters to line-bundle classes is an isomorphism.
Sections of $\mathcal O(iH_b+jL)$ are exactly the corresponding semi-invariant regular functions on $\mathcal T$, so extending functions across codimension two proves \eqref{eq:cox} with its stated grading.
All generator degrees are in the first quadrant; both axis degrees occur.
Therefore the effective cone is exactly the orthant, not merely contained in it.

Since $X$ is normal and $X\setminus U$ has codimension at least two, restriction identifies its Weil class group with $\Pic(U)$.
The same calculation on the smooth locus of $Y$ (using the nonzero base and nonzero fibre open) shows $\operatorname{Cl}(Y)=\Z H_b\oplus\Z L$; both generators extend as Cartier classes, so $\Pic(Y)=\operatorname{Cl}(Y)$. A Cartier divisor on $X$ pulls back to a class $iH_b+jL$ having degree zero on every contracted base line. On that line $H_b$ has degree one and $L$ degree minus one, since $H_b+L=f^*H$.
Thus $i=j$.
Conversely $H$ realizes that primitive class.
This gives $\Pic(X)=\Z H$ and, since the same argument applies to any nonzero multiple of $H_b$, non-$\Q$-factoriality.
The anticanonical class has degree $(3,3)$ in the class group.
The orthant integral in the convention of \eqref{eq:BT} is $\int_{u,v\ge0}e^{-3u-3v}\,du\,dv=1/9$.
All generators and the descent computation are defined over $\Q$, so the geometric Picard lattice has trivial Galois action. In particular $H^1(\Q,\Pic(U_{\overline\Q}))=0$, since a continuous homomorphism from a profinite group into a free discrete abelian group has finite, hence zero, image.
\end{proof}

\subsection{The primitive height and measure directly on the torsor}
\begin{proposition}[Exact arithmetic realization of the torsor]\label{prop:torsor}
For $k=\Q$, the rational points on $U$ are the orbits of \eqref{eq:torus} on $\mathcal T(\Q)$.
Each orbit has exactly one base representative with primitive integral coordinates and first nonzero entry positive, and exactly two primitive integral fibre representatives for that base.
The primitive nine-coordinate projective height is $TR$ exactly, and its cube is the anticanonical height. In these coordinates the local densities and real radial factor follow directly from the degree $(3,3)$ of the torsor's residue form.
\end{proposition}
\begin{proof}
The quotient charts in the preceding proof lift every rational point; equivalently $H^1(\Q,\mathbb G_m^2)=0$.
First use the $s$-scaling to clear the base denominators and divide by the gcd, fixing its sign.
With that scaling fixed use $r$ to clear the fibre denominators and divide by the gcd of all five fibre entries.
Only $r=\pm1$ remains.
Over every prime, one base entry is a unit, so the common divisor of the nine entries $x,y,z,a_iw_j$ is exactly the common divisor of the five fibre entries.
Their maximum archimedean absolute value is $TR$.
Since $-K_X=3H$, the height is precisely $T^3R^3$, with no constant of comparability.

For the general relation between universal torsors and Tamagawa measures, see \cite{Salberger} and \cite[Sections 3.2--3.3]{CKRS}. On the affine hypersurface, the Leray residue of the eight-coordinate top form has weight $(3,3)$ under the two torus scalings: the total coordinate weights are $(6,5)$ and the equation has weight $(3,2)$.
Its absolute measure on a local quotient chart is a product of multiplicative radial measures and a five-dimensional quotient residue.
For instance in the chart $b=w_1=1$, solving for $w_2$ gives the quotient residue $dA\,dC\,dx\,dy\,dz/(AC)$, up to sign, with $A=a/b$, $C=c/b$.
The degree of this residue under a change of representatives is canceled by dividing by the cube of the maximum of the nine projective coordinates.
This verifies the local canonical metric without any counting limit.

At a finite prime choose both primitive representatives.
The remaining group is $(\Z_p^*)^2$, of multiplicative measure $(1-p^{-1})^2$ for $|ds/s|\,|dr/r|$.
The projective-coordinate maximum is one. By local disintegration the projective measure is therefore the primitive affine density (integrated also over primitive base coordinates) divided by $(1-p^{-1})^2$.
The convergence factors $(1-p^{-1})^2$ from the split Picard rank two cancel precisely this denominator.
The remaining global normalization is $\lim_{s\to1}(s-1)^2\zeta(s)^2=1$.
The affine cones at zero and the deleted coordinate divisors have local measure zero, so using quotient charts introduces no unaccounted mass.
The same disintegration applies with a Brauer sign, which is constant along the torus orbit.

For a nondegenerate real base direction $\theta=t/T$, write $I(\theta)$ for the affine Leray mass of
\[
 \theta_a u_1^2+\theta_c u_2^2+\theta_b u_3^2-\theta_a\theta_b\theta_c w_1w_2=0,
 \qquad \max(|u_1|,|u_2|,|u_3|,|w_1|,|w_2|)\le1,
\]
where the Leray measure is defined by the ambient Lebesgue measure and the displayed equation. It includes both signs of the fibre representative; the cone vertex is ignored as a null set. At infinity fix the base sign and allow both fibre signs.
Write $T=s_0$ and $R=r_0$ for positive radial variables.
The nine-coordinate norm is $s_0r_0$.
The Leray form scales by $s_0^3r_0^3$; integrating $s_0^3ds_0/s_0$ and $r_0^3dr_0/r_0$ from zero to one gives $1/9$.
There are two fibre signs and one chosen base sign, so the affine real base-plus-fibre unit-region integral is $2/9$ times the projective volume.
Explicitly the fibre residue with $v$ replaced by $v/T$ is unchanged by the determinant $T^3$ and equation factor $T^3$; hence this unit-region integral is exactly the base integral of $I(t/T)$.
The same identity holds on fixed angular subsets or with a sign.
More generally, let $\phi$ be an even compactly supported continuous physical weight on $\R^5$, and choose a real representative with fixed base sign and relative fibre direction
\[
 \widehat z=\frac{(x/T,y/T,z/T,w_1,w_2)}{R}.
\]
Its induced weight on the real projective chart is
\begin{equation}\label{eq:radial-weight}
 W_\phi(P)=3\int_0^\infty\phi(r\widehat z)r^2\,\dd r.
\end{equation}
The evenness of $\phi$ makes this independent of the remaining fibre sign. In the affine fibre integral, radial integration gives $W_\phi/3$ for each sign; the base radial integral gives $1/3$.
Thus the weighted affine base--fibre integral, with base sign fixed and base radius at most one, equals $2/9$ times the projective integral with weight $W_\phi$. In particular the unit-cube indicator induces weight one.
This proves the real conversion factor $9/2$ and the two finite-place quotient factors independently of the analytic mean. In particular the fibre count's division by two for its primitive signs must still be made after the affine density calculation; it is not a second Brauer-orthogonality factor.
\end{proof}

\subsection{Brauer residues, simple connectedness and thin deletion}
\begin{theorem}[The sole transcendental class and the square deletion]\label{thm:brauer}
For the fivefold constructed above over $\Q$,
\[
 \Br U/\Br\Q\simeq\Br U_{\overline\Q}\simeq\Z/2,\qquad
 \Br_1 U=\Br\Q,\qquad \pi_1^{\rm et}(U_{\overline\Q})=1.
\]
The generator is $\gamma=(-a/b,-c/b)-(-1,-1)$.
The nonzero-square locus on $abcw_1w_2\ne0$ is the image of the generically degree-two cover given by adjoining $\sqrt{-w_2/w_1}$; this is a nontrivial extension of the function field.
Consequently the exceptional set $\Theta_5$ consisting of the degenerate base, the zero split-coordinate product (including the contracted locus), and the square image is thin.
The model is rational and has nonthin rational points.
These conclusions require no analytic counting theorem.
\end{theorem}
\begin{proof}
We give the residue calculation over $k=\Q$ and over $k=\overline\Q$, using the standard purity and residue formalism (see \cite{CTS}).
Write $F=k(\Pp^2)$.
The generic fibre of $U$ is the smooth rational projective three-dimensional quadric with the conic $w_1=w_2=0$ removed.
This removal has codimension two, so purity and birational invariance of the Brauer group on the smooth proper quadric identify its Brauer group with $\Br F$.
Thus a class on $U$, restricted to the generic fibre, is the pullback of a unique base class, and its values in the total function field determine it.
The flat family has no vertical prime divisor above a base point.
Above every non-coordinate base divisor the generic fibre is geometrically integral and reduced.
Above a coordinate divisor it is reduced, geometrically two distinct hyperplanes, irreducible over that divisor's function field; the quadratic extension splitting the hyperplanes is its full relative constant field.
The generic points remain in $U$, as the removed conic and the vertex do not contain a hyperplane. At such a multiplicity-one vertical divisor the residue of a pulled-back Brauer class is the restriction of its base residue to the fibre function field.
Therefore the only possible nonzero residues of an extendible class lie in the respective order-two subgroups generated by
\[
 [-c/b]\quad(a=0),\qquad [-a/c]\quad(b=0),\qquad [-a/b]\quad(c=0).
\]
Indeed the kernel of restriction of a finite character to a regular extension is zero; for the quadratic constant extension it consists exactly of the characters factoring through that quadratic extension.
The tame symbols of $(-a/b,-c/b)$ give precisely the three listed classes (at $b=0$ the two argument valuations are both $-1$). At each intersection of two coordinate lines the indicated residues have odd valuation, so the codimension-two compatibility of residues forces the corresponding two binary coefficients to agree.
The three coefficients are consequently all equal.
Subtract the displayed quaternion if they are nonzero.
The remaining base class is unramified on $\Pp^2$ and hence constant.
Conversely the quaternion residues vanish upon pullback at every vertical divisor; the horizontal divisors have trivial base valuation.
Purity on $U$ proves extension.
This identifies the entire quotient, not just an exhibited subgroup.
Its nonzero class remains nonzero geometrically by the nontrivial base residue and injectivity of the Brauer map to the rational generic fibre.
Constants inject since there is a rational point in $U$, for example the fibre point $[1:0:0:1:1]$ at $[1:1:1]$.
The normalized constant $(-1,-1)$ does not affect the residue calculation.
These observations give the first two group assertions.

For simple connectedness work over $\overline\Q$. A connected finite \'etale cover of $U$ restricts on the geometric generic fibre to a trivial cover: the smooth projective quadric is geometrically simply connected, and removing its codimension-two conic does not change the \'etale fundamental group.
The extension of function fields is therefore obtained by base change from a finite extension $F'/F$. At every base divisor, a multiplicity-one smooth point of the generic vertical fibre gives a vertical valuation with ramification index one over the base valuation. To justify the ramification assertion, pass to a strict henselian discrete valuation ring of the base at the divisor. In characteristic zero a finite ramified extension is tame and, after unramified base change, has a branch obtained by adjoining an $e$th root of the uniformizer with $e>1$. At the generic point of a multiplicity-one component the same base uniformizer has valuation one.
Even after extending the residue field and henselizing there, adjoining that root has ramification index $e$, since its valuation is $1/e$.
Such a branch of the pullback must occur: the total-space function field is regular over $F$ by geometric integrality of the generic fibre, and the finite cover descending from $F'$ is the normalization in the base-changed field.
After strict henselization the corresponding local branch of this normalization is the tame ramified branch just described.
This contradicts \'etaleness of the cover.
Thus $F'/F$ is unramified over every divisor of $\Pp^2$; purity of the branch locus and simple connectedness of projective space make it trivial.
This proves the assertion for $U$.

In the rational chart $b=w_1=1$, the function $-w_2/w_1$ equals $-(Ax^2+Cy^2+z^2)/(AC)$.
Over $k(A,C)$ the ternary polynomial is of rank three, hence geometrically irreducible as a polynomial (a product of two linear forms has rank at most two).
Its valuation along that irreducible divisor is one, so the function is not a square.
The indicated double cover of the nonzero open is therefore generically finite of degree two with no birational section.
Its rational image is exactly the nonzero-square condition there.
Adding proper closed coordinate and contraction loci gives the stated thin set.
Rationality follows from the same chart by solving for $w_2$, and Hilbert irreducibility gives nonthinness.
\end{proof}

\section{Local norm lattices and density estimates}\label{sec:local}
At every prime $p$ we consider primitive base triples with nonzero entries. A prime is called simple if $v_p(abc)=1$, and the good simple primes are odd.
Its splitting condition is the quadratic character of the product of the two other base coordinates with a minus sign.
For an odd prime of total valuation at least two, or at the prime two, we use the following cover.
The same cover controls the local mass, which is essential when we exhaust both actual points and formal measures.
\subsection{A valuation-sensitive cover at every prime}
For a primitive base $t=(a,b,c)$ over $\Z_p$ with $D=abc\ne0$, put $J=v_p(D)$, and write
\[
 F_t(v)=\frac{ax^2+cy^2+bz^2}{D},\qquad
 \mathcal I_t=\{v\in\Z_p^3:F_t(v)\in\Z_p\}.
\]
A branch is a full $\Z_p$-lattice contained in $\mathcal I_t$.
The covering is not intended to be disjoint.
Related lattice-covering arguments for primitive zeros of ternary forms appear in \cite[Lemma 2.6]{BHBsurfaces}.
Here we need a cover of the entire norm-integral locus, including nonzero norms and nonprimitive vectors, with an index bound and a summable valuation-dependent branch count.

\begin{theorem}[Valuation-sensitive all-prime covering]\label{thm:cover}
There is an exact finite cover of $\mathcal I_t$ by branches containing $p^J\Z_p^3$.
Every branch has index at least $p^J$ for odd $p$, and at least $2^{J-1}$ for $p=2$.
For odd $p$, if at most one base entry has positive valuation, at most $J+1$ branches suffice. If two entries have positive valuation, at most
\[
 C p^{\lfloor(J-2)/2\rfloor}
\]
branches suffice, with an absolute constant $C$.
For $p=2$ at most $C2^{\lceil J/2\rceil}$ suffice. At a simple odd prime there are exactly two root-hyperplane branches of index $p$ in the split case, or one branch of index $p^2$ in the nonsplit case. In the latter case the integral norm on the branch has rank one modulo $p$, and each of its integral values $N$ has $(-N/p)\ne1$.
For $J=2,3$ with two positive valuations the construction below uses at most two branches.
\end{theorem}
\begin{proof}
Permute base entries together with their corresponding ternary coordinates, and divide by a base unit, also rescaling ternary variables by that unit. We may then take $b=1$, $a=p^\alpha A$, $c=p^\beta C_0$, $A,C_0\in\Z_p^*$, $0\le\alpha\le\beta$, $J=\alpha+\beta$.
The defining congruence is
\begin{equation}\label{eq:cong}
 z^2+p^\alpha A x^2+p^\beta C_0 y^2\equiv0\pmod {p^{\alpha+\beta}}.
\end{equation}
If $\alpha=0$ and $p$ is odd, only the unit binary form $z^2+A x^2$ matters. If split, it is a product of two independent integral linear forms, so the $J+1$ pairs of complementary divisibilities cover its product congruence. If nonsplit, both variables must have valuation at least $\lceil J/2\rceil$: the valuation of the binary form is twice the smaller of their valuations, by anisotropy modulo $p$.
This gives one branch.
The case $J=0$ requires no restriction.

For the general construction reduce \eqref{eq:cong} modulo $p^\alpha$.
Necessarily $z=p^{\lceil\alpha/2\rceil}Z$.
Dividing the congruence by $p^\alpha$ and setting $Y=p^{\lfloor(\beta-\alpha)/2\rfloor}y$ gives
\[
 p^{\alpha\bmod2} Z^2+A x^2+p^{(\beta-\alpha)\bmod2} C_0Y^2\equiv0\pmod {p^\beta}.
\]
These substitutions are injective on the indicated full sublattice; no division of a variable outside its prescribed divisibility is used. If $\alpha$ is odd and $\beta$ even, reduction modulo $p$ forces $p\mid x$; write $x=pX$ and divide by $p$. In the other three parity cases do not divide further.
The reduced modulus exponent $m$ and coefficient valuations are therefore
\[
\begin{array}{c|c|c}
(\alpha\bmod2,\beta\bmod2)&m&\text{valuations, up to permutation}\\ \hline
(0,0)&\beta&(0,0,0)\\
(0,1)&\beta&(0,0,1)\\
(1,0)&\beta-1&(0,0,1)\\
(1,1)&\beta&(0,0,1).
\end{array}
\]
Thus three unit coefficients occur at an even exponent, and two units and one coefficient of valuation one at an odd exponent.
This table also handles $\alpha=0$ at two. We can cover the full reduced integral coordinate space first, and take inverse images on the actual image sublattice afterwards.

Here is the covering argument for these reduced forms $Q$.
Remove common content $p^j$ of a vector.
For $2j\ge m$, the single lattice $p^{\lceil m/2\rceil}\Z_p^3$ suffices.
Otherwise the divided vector is primitive and has $Q(v)\equiv0\pmod {p^n}$, where $n=m-2j>0$.
For $n=1$ the zero set of the rank-two reduction at odd $p$ is a union of at most two linear spaces; at two the diagonal form modulo two is a linear function on the residue vectors, so its kernel is one space.
Treat this last-content case using these spaces, scaled by $p^j$ (the higher-content lattice is then redundant).
For $n\ge2$ set $\ell=\lceil n/2\rceil$, except that for odd $p$ and odd $n$ put $\ell=(n-1)/2$.
Group the primitive zeros by projective direction modulo $p^\ell$, and for each occurring direction choose an actual primitive $r$ with $p^n\mid Q(r)$.
With $B_Q(r,w)=Q(r+w)-Q(r)-Q(w)$ put
\begin{equation}\label{eq:lat}
 \mathcal L_r=\{c r+p^\ell w:c\in\Z_p,\ w\in\Z_p^3,
                 \ B_Q(r,w)\equiv0\pmod {p^{n-\ell}}\}.
\end{equation}
This is a full lattice: it is the sum of the line $\Z_pr$ and the sublattice $p^\ell\{w:B_Q(r,w)\equiv0\pmod{p^{n-\ell}}\}$, which contains $p^n\Z_p^3$.
The expansion used below is
\[
 Q(cr+p^\ell w)=c^2Q(r)+cp^\ell B_Q(r,w)+p^{2\ell}Q(w).
\]
For containment in the zero congruence the scalar $c$ need not be a unit; for coverage of a primitive direction it can always be chosen to be a unit.
For a primitive vector with the same projective direction as $r$ modulo $p^\ell$, take $c$ a unit and write it as $cr+p^\ell w$.
When $2\ell\ge n$ the quadratic expansion immediately proves its containment in the zero congruence and its coverage of the given direction. In the exceptional choice $n=2\ell+1$ at odd $p$, $r$ cannot reduce to the radical of the rank-two form: a primitive vector reducing there has norm of valuation exactly one, not at least three. In the rank-two space modulo $p$, the orthogonal complement of a nonradical isotropic direction is its own line plus the radical; the norm vanishes on this complement.
Consequently the linear condition in \eqref{eq:lat} implies $p\mid Q(w)$, so the lattice is still contained in the congruence.
Conversely a primitive zero in that direction has an expression with $c$ a unit.
Reduction of the expansion modulo $p^{2\ell}$ first yields $p^\ell\mid B_Q(r,w)$, hence $p\mid Q(w)$, and reduction modulo $p^{2\ell+1}$ gives the required stronger linear condition.
This checks both inclusions without assuming an exact $p$-adic isotropic lift.

For each content exponent $j$, use the lattices just constructed multiplied by $p^j$ in the original reduced space. At odd $p$ the occurring primitive directions are smooth modulo $p$ (the preceding radical argument covers the odd exponent); there are $O(p)$ of them and at most $p$ lifts per further projective digit by Hensel lifting in a unit-pivot chart.
Their number is $O(p^\ell)$, hence $O(p^{\lfloor n/2\rfloor})$ for our choices. At $p=2$, for $n\ge2$ exactly two of the unit-coefficient variables are odd: reduction modulo two gives even parity, and in the rank-two case both unit variables even would contradict the congruence modulo four and primitivity.
Choose a unit-coefficient odd pivot and normalize it to one. In the rank-two case these are exactly the two unit-coefficient coordinates; in the rank-three case there are exactly two odd coordinates.
For each pivot and parity pattern, choose the third coordinate arbitrarily modulo $2^\ell$.
The equation determines the square of the other odd coordinate modulo $2^\ell$, since its coefficient is a unit.
There are at most four roots of an odd residue at this modulus (also for $\ell=1,2$).
This gives $O(2^\ell)$ directions.
Summing over content exponents is a geometric series and proves the reduced bounds $O(p^{\lfloor m/2\rfloor})$ at odd primes and $O(2^{\lceil m/2\rceil})$ at two. If $\alpha>0$, the parity table gives $\lfloor m/2\rfloor\le\lfloor(J-2)/2\rfloor$: for even $\alpha$ use $\alpha\ge2$, and for odd $\alpha$ use the parity or the extra division in the table. At $J=2$ or $3$ with $\alpha>0$ the reduced modulus exponent is $m=1$, so at most two branches suffice.
Pulling back the reduced lattices gives the claimed counts.

Finally enlarge each branch by $p^J\Z_p^3$, which does not change norm integrality because the original norm denominators divide $p^J$ and its polarized cross terms against this added sublattice are integral.
For a branch of index $p^e$, its norm Gram determinant has valuation $2e-2J$, since the original Gram determinant is $D^{-2}$. At odd $p$ its Gram matrix is integral, yielding $e\ge J$; at two the doubled Gram matrix is integral, yielding $3+2e-2J\ge0$ and $e\ge J-1$. At a simple nonsplit prime, e.g. $p\mid a$ with $b,c$ units, the branch is $y,z\in p\Z_p$.
Its norm modulo $p$ is $x^2/(bc)$, with $(-bc/p)=-1$. At a simple split prime the two branches are the two distinct root hyperplanes.
These verify the stated index and character restrictions.
\end{proof}

\begin{remark}[Finite verification of the reduced congruences]\label{rem:directions}
As a supplementary check of the projective-direction construction in \eqref{eq:lat}, we enumerated primitive projective zeros of the reduced diagonal forms modulo $p^n$ for $p=2,3,5,7$ and $1\le n\le8,6,4,4$, respectively, using unit square-class representatives for the coefficients.
The enumeration covered 505 coefficient--modulus cases and 86483 primitive projective zeros.
For each $n\ge2$ we checked the polar congruence for every zero relative to its chosen representative and tested the quadratic and polar forms on generators of each of the 3660 resulting lattices.
For each direction we normalize the first unit coordinate to one. At two we take odd representatives modulo $2^{\min(n,3)}$, and at odd $p$ we take one square and one nonsquare unit.
The third coefficient is multiplied by $p$ for odd $n$.
\end{remark}

\subsection{Local density majorants and their moments}
The cover also controls the affine fibre density directly, without a separate estimate of a singular square-root congruence for each base valuation.
This is relevant because the counting and measure exhaustion must use compatible local weights.
\begin{proposition}[Product-density formula on the norm-integral locus]\label{prop:density}
Let $\sigma_p(t)$ denote the primitive affine density of $ax^2+cy^2+bz^2-Dw_1w_2=0$ at a fixed primitive nondegenerate base.
The limit defining this density exists at every prime and satisfies
\begin{equation}\label{eq:density}
 \sigma_p(t)=(1-p^{-3})(1-p^{-1})p^J
       \int_{\mathcal I_t}\bigl(1+v_p(F_t(v))\bigr)\dd v,
\end{equation}
where Haar measure on $\Z_p^3$ is normalized to one, and the zero-norm set of measure zero is ignored. In particular $\sigma_p(t)\ll (J+1)K_p(t)$, with absolute constant, where $K_p(t)$ is the number of branches in Theorem~\ref{thm:cover}.
\end{proposition}
\begin{proof}
For $m\ge1$ and $N\in\Z_p$ put $\rho_m(N)=p^{-m}\#\{(u,w)\bmod p^m:uw\equiv N\pmod {p^m}\}$. If $v_p(N)=h<m$, splitting according to $v_p(u)=0,\ldots,h$ gives $\rho_m(N)=(1-p^{-1})(h+1)$. If $p^m\mid N$, the terms with $v_p(u)<m$ each contribute $1-p^{-1}$, and $u=0$ contributes one.
Thus $\rho_m(N)\le1+\min(m,v_p(N))$.
For $k>J$, the normalized \emph{unrestricted} count modulo $p^k$ of the five-variable equation is exactly
\[
 p^J\int_{\mathcal I_t}\rho_{k-J}(F_t(v))\dd v.
\]
Indeed the three original ternary residues determine the norm modulo $p^{k-J}$ on $\mathcal I_t$; the two binary residues lift from modulus $p^{k-J}$ with $p^{2J}$ choices.
The normalization is $p^{-4k}$, giving the factor $p^J$.

To justify passage to the limit, use a branch $\Lambda$ of index $p^e$ from Theorem~\ref{thm:cover}.
Its norm in a lattice basis is an integral quadratic polynomial.
Its coefficient content has valuation $s\le J$, since $p^J$ times the original $z$-basis vector lies in $\Lambda$ and has norm of valuation $J+v_p(b)$ in the displayed ordering; choose the coordinate whose coefficient in the numerator is a unit, so the valuation is exactly $J$.
After dividing by $p^s$, the polynomial has a unit coefficient. It takes a unit value on some vector: modulo odd $p$ a nonzero quadratic polynomial cannot vanish at every vector, and modulo two its diagonal monomials reduce to distinct linear monomials while the mixed monomials remain distinct squarefree monomials.
That vector is primitive and can be extended to a lattice basis. In this basis the coefficient of its square variable is a unit.
Fixing the other two coordinates, complete the square in that variable; the number of roots modulo $p^h$ is $O(p^{\lfloor h/2\rfloor})$ for odd $p$. At two, use $(2Au+B)^2\equiv B^2-4AC\pmod {2^{h+2}}$ for the univariate polynomial $Au^2+Bu+C$, $A$ a unit.
The square-root count at this modulus gives $O(2^{h/2})$ possibilities.
Thus the probability that the content-free norm is divisible by $p^h$ is $O(p^{-h/2})$ uniformly in all coefficients, including the dyadic case.
The expected valuation on $\Lambda$, with its probability Haar measure, is at most $J+O(1)$.

Summing these integrable majorants over the branches, with their ambient Haar weights $p^{-e}$, proves that $p^J\int_{\mathcal I_t}(1+v_p(F_t(v)))\dd v\ll (J+1)K_p(t)$, because $p^{J-e}\le1$ at odd $p$ and is at most two at $p=2$.
Dominated convergence gives the unrestricted limit. To impose primitivity, subtract the residues whose five coordinates all lie in $p\Z_p$.
For $k\ge2$ their normalized contribution is $p^{-3}$ times the unrestricted density at level $k-2$: dividing the vector by $p$ divides the homogeneous equation by $p^2$ and leaves $p^5$ lifts.
Taking limits proves \eqref{eq:density} and the bound.
The argument applies whether or not the quadric reduction is smooth.
\end{proof}

\begin{corollary}[Sharp bad-vector moment for a common majorant]\label{cor:moment}
On primitive bases let $\mathbf b=(b_1,b_2,b_3)$ contain the complete dyadic part and every odd prime with total valuation $J\ge2$, and put $b_*=b_1b_2b_3$. A common multiplicative majorant $C_*(\mathbf b)$ for the number of local bad branches and the product of their bad-prime primitive fibre densities (the density at each bad prime, not a sum over branch overlaps) can be chosen with factors
\[
 C_p(J)=\begin{cases}
 1,&p>2,\ J=0,\\
 C(J+1)^2p^{\lfloor(J-2)/2\rfloor},&p>2,\ J\ge2,\\
 C(J+1)2^{\lceil J/2\rceil},&p=2,
 \end{cases}
\]
where $C\ge1$ is absolute.
For every $0<\theta<1/2$ and fixed $\eta>0$,
\begin{equation}\label{eq:moment}
 \sum_{\mathbf b} C_*(\mathbf b)b_*^{-1+\theta}
                 \prod_{p\mid b_*}(1+p^{-\eta})<\infty.
\end{equation}
The range is sharp for such a positive majorant of the branch number on all primitive bad valuation patterns: at $\theta\ge1/2$ no majorant at least one on each of these patterns can make the series converge.
This sharpness is not a statement about actual rational-point moments.
\end{corollary}
\begin{proof}
At odd primes use Theorem~\ref{thm:cover}, including the $J+1$ bound when only one valuation is positive, and Proposition~\ref{prop:density}.
The dyadic estimate follows from the same two results.
Extend the displayed weights to all bad exponent triples if desired, for purposes of upper bounding sums over primitive bases.
There are at most $\binom{J+2}{2}$ triples of total exponent $J$.
For $p>2$ and $J\ge2$,
\[
 \lfloor(J-2)/2\rfloor-J(1-\theta)
 \le -1-J(1/2-\theta).
\]
The sum over $J\ge2$ with its polynomial factors is therefore $O_\theta(p^{-1-2(1/2-\theta)})$, uniformly over odd primes.
The factor $1+p^{-\eta}$ is harmless; the factor at two converges geometrically.
This proves the Euler-product assertion.
For necessity retain just bad vectors $(p^2,1,1)$ at odd primes, each of which is an admissible primitive valuation pattern and needs at least one branch.
Their contribution is at least $\sum_{p>2}p^{-2+2\theta}$, divergent when $\theta\ge1/2$.
\end{proof}

For a primitive integer base write $t_i=\epsilon_i b_i u_i$ with $\epsilon_i\in\{\pm1\}$, where $\mathbf b$ contains the full dyadic and odd nonsimple part, $b_*=\prod_i b_i$, and the positive $u_i$ are jointly squarefree and coprime to $2b_*$.
Let $q(t)$ be the product of odd simple nonsplit primes. By Chinese remaindering the local branches, one obtains global integral norm lattices in $\Z^3$, containing every vector with integral $F_t$ and with index at least $|D|q(t)/2$.
Indeed each local index is at least $p^J$, except for a possible factor $2^{-1}$ at two, and at an odd simple nonsplit prime it is $p^2$.
The simple nonsplit local norm condition is retained on each global branch.
Their number is bounded by $C_*(\mathbf b)$ times the product of two at simple split primes and one at simple nonsplit primes. In normalized coordinates of Section~\ref{sec:lattices} this gives covolume at least $q(t)/2$.

\section{Real reduction and integral lattice shapes}\label{sec:lattices}
For a nondegenerate base define
\[
 M(t)=\prod_i(T/|t_i|)^{1/2},\qquad
 P_t=\operatorname{diag}(|bc|^{-1/2},|ab|^{-1/2},|ac|^{-1/2}),\qquad S_t=T^{-1}P_t^{-1}.
\]
Then $F_t(v)=f(P_tv)$, where $f$ has diagonal entries $\pm1$ and signature $(3,0)$ or $(1,2)$.
The rational norm structure is carried along by this real identification (for the pure norm of a quaternion algebra and its split realization see \cite{Voight18}).
The diagonal entries of $S_t$ lie between $1/M(t)$ and $1$, and $|\det P_t|=1/|D|$.
The physical ternary relative box is $\|S_t P_tv\|_\infty\le Y$. If $f$ is definite, the additional bound $|f(P_tv)|\le Y^2$ already gives a Euclidean ball; otherwise we use the following construction.
The norm has square determinant in rational coordinates; its rationally isotropic case is the split matrix norm $ik-j^2$. In the anisotropic case it is the pure norm of the quaternion algebra $(-a/b,-c/b)$; for example the standard pure basis of that quaternion has norms $a/b,c/b,ac/b^2$, which become $1/(ab),1/(bc),1/(ac)$ on rescaling the three basis elements by $1/a,1/c,b/(ac)$, respectively, and permuting the first two coordinates.
Thus splitting, anisotropy, and the local rank-one conditions agree with the raw Hilbert symbols.
For a definite form use the identity covering.
For related ellipsoidal reduction and lattice-basis bounds for quadratic-form counting, see \cite[Lemmas 2.2--2.4]{BHBsurfaces}.
\begin{lemma}[Real relative-box cover on the fivefold]\label{lem:real}
For each nondegenerate indefinite base $t$ there are $O(M(t))$ determinant-one-in-absolute-value real isometries $g$ of $f$, independently of $Y$, such that
\[
 \{v':\|S_tv'\|_\infty\le Y,\ |f(v')|\le Y^2\}
 \subset\bigcup_g\{v':|gv'|\le C Y\},\qquad
 \|S_tg^{-1}u\|_\infty\le C|u|.
\]
The constant $C$ is absolute. In particular an integral null vector in a transported branch of length less than $1/2$ pulls back to a nonzero original integral null vector of height at most $CT$.
\end{lemma}
\begin{proof}
We give the real covering argument in normalized coordinates. At unit radius the region is contained in the ball of radius $\sqrt3M(t)$. In the orthonormal Euclidean light-cone basis $e_+,e_-,e_0$ of a spatial angular sector of width $1/J$ in a dyadic annulus of radius $J\gg1$, its coordinates have sizes $a_0\asymp J$, $b_0=O(1/J)$, $c_0=O(1)$ after choosing the outgoing null direction for that sector and the time sign.
Indeed if $t$ is the time coordinate, $r$ is the spatial radius and $\varphi=O(1/J)$ is the angular deviation from the sector centre, then $|t|,r\asymp J$, $||t|-r|=O(1/J)$ by $|t^2-r^2|\le1$, and $r\sin\varphi=O(1)$.
Hence $|t|-r\cos\varphi=O(1/J)$.
The two light-cone coordinates are the corresponding sum and difference divided by $\sqrt2$.
Separate the two signs of the time coordinate.
For a sector meeting the physical box, a point in the intersection forces $\|S_te_+\|_\infty=O(1/J)$, since $\|S_t\|\le1$.
The boost multiplying $e_+,e_-$ by $J^{-1},J$ and fixing $e_0$ sends the sector into a bounded ball, and $S_tg^{-1}$ is bounded on all three basis vectors, including $Je_+$.
There are $O(J)$ sectors, and summing over dyadic $J$ gives $O(M(t))$ maps.
Include the identity for the inner ball.
Homogeneity proves the result at every radius.
The transported branch is $gP_tL$ for a sublattice $L\subset\Z^3$, so the pulled-back vector really is integral in the original coordinates; division by its content gives a primitive original null witness if desired.
\end{proof}

\begin{lemma}[A common matrix box at every cusp depth]\label{lem:matrix}
Let $\Lambda$ be a full norm-integral lattice in a rationally split ternary space as above. In every real normalized ball $\|v\|\le C_0Y$, $Y\ge1$, its vectors inject into integral triples $(i,j,k)$ satisfying
\begin{equation}\label{eq:matrixbox}
 f(v)=ik-j^2,\qquad |i|\ll_{C_0} AY,\quad |j|\ll_{C_0}Y,\quad |k|\ll_{C_0}Y/A
\end{equation}
for some $A\ge1$ depending on the lattice and real isometry, not on $Y$.
There is no restriction on the covolume of $\Lambda$. In particular the number of solutions $f(v)=w_1w_2$, $|w_1|,|w_2|\le C_0Y$, with $-w_1w_2\notin\Q^2$ (zero excluded) is $O_{C_0}(Y^3)$, without any primitivity condition.
\end{lemma}
\begin{proof}
Identify the rational norm with the determinant on trace-zero matrices. If $e_1,e_2,e_3$ are the images of a basis of $\Lambda$, then $e_i^2=-f(e_i)1$ and $e_ie_j+e_je_i=-(f(e_i+e_j)-f(e_i)-f(e_j))1$ have integral scalar coefficients. By commuting factors and reducing squares, the unital algebra over $\Z$ they generate is spanned over $\Z$ by the eight ordered squarefree monomials.
Together with the identity, the three basis elements span the rational matrix algebra.
The resulting ring $\mathcal O$ is therefore an order. If $L_0=\Z^2$, then $L=\mathcal O L_0$ is a full lattice: it is generated by the action of the eight displayed monomials on the two standard basis vectors, contains $L_0$, and has bounded denominators. It is stable under $\mathcal O$ by ring closure.
Thus the image of $\Lambda$ is contained in the trace-zero part of $\operatorname{End}_{\Z}(L)$.
This is the standard stable-lattice construction for orders in a split matrix algebra; cf. \cite[Section 10.5]{Voight18}.
The point here is its use before a shape-sensitive integer-box estimate.

Here it is important to use the correct real norm and not assume that the rational matrix isometry is Euclidean.
Fix a real identification $f=ik-j^2$ whose map and inverse have bounded Euclidean norm in the normalized signature coordinates.
Any other real linear isometry of the trace-zero determinant space differs from it by conjugation by an element of $\operatorname{GL}_2(\R)$, up to multiplication by $-1$.
Indeed the projective null conic consists of nonzero nilpotent trace-zero matrices, parametrized by their kernel line in $\R^2$.
Every real projective automorphism of this conic is induced by an automorphism of $\Pp^1_\R$, hence by matrix conjugation.
Two projective linear transformations agreeing on this conic agree on four points in general position, so coincide on the projective plane.
The scalar ambiguity is $\pm1$ by preservation of the determinant. Consequently, for our fixed real identification the enclosing matrix lattice is still the trace-zero endomorphism ring of a full real two-dimensional lattice, with the harmless overall sign ignored.

Choose a Gauss-reduced basis of this two-dimensional lattice.
Its lengths are $l_1\le l_2$ and its angle is bounded away from zero and $\pi$.
Write its basis matrix as $g=U\operatorname{diag}(l_1,l_2)$, where the two columns of $U$ are unit vectors and $\|U\|+\|U^{-1}\|\ll1$. A bounded physical matrix $M$ has parameter matrix $g^{-1}Mg$ with diagonal entries $O(Y)$, upper-right entry $O(Yl_2/l_1)$ and lower-left entry $O(Yl_1/l_2)$. On the endomorphism ring the parameter matrix is integral; write it as $\left(\begin{smallmatrix}j&i\\-k&-j\end{smallmatrix}\right)$.
This proves \eqref{eq:matrixbox} with $A=l_2/l_1$. Conversely, a parameter elementary upper triangular nilpotent matrix has physical norm $O(1/A)$, a fact used below.

For completeness the integer-box estimate is elementary.
Enlarge the three enclosing scales by fixed constants and put $I=AY$ and $K=Y/A$, so $IK=Y^2$.
The square exclusion removes $k=0$, and the zero exclusion removes $w_1=0$. If $CK<1$ the count is zero.
Fix a nonzero $k$ with $|k|\le CK$ and a nonzero $w_1$ with $|w_1|\le CY$.
The congruence $j^2+w_1w_2\equiv0\pmod {|k|}$ requires $d(g_0)\mid j$, where $g_0=(|k|,|w_1|)$ and $d(g_0)=\prod_{p^r\Vert g_0}p^{\lceil r/2\rceil}$.
When soluble it puts $w_2$ in one progression of difference $|k|/g_0$.
Also $|j^2+w_1w_2|\le CI|k|$, so the admissible real interval has length $O(\min(Y,I|k|/|w_1|))$.
Counting by length divided by the progression difference plus one, the total endpoint contribution is $O(Y^2K)$, by simply counting the triples $(j,w_1,k)$.

For the length contribution, overcount the $w_1$ of gcd $g_0$ by all nonzero multiples of $g_0$.
Splitting the harmonic sum at $|w_1|=I|k|/Y$ bounds the sum of the interval lengths by
\[
 O\left(\frac{I|k|}{g_0}\left(1+\log\frac{C'K}{|k|}\right)\right),
\]
where $C'$ is a fixed sufficiently large constant.
The splitting threshold is at least $g_0$ since $I/Y=A\ge1$.
Multiplying by $g_0/|k|$ and then by the number $O(1+Y/d(g_0))=O(Y/d(g_0))$ of allowed $j$ gives the bound; here $d(g_0)\le g_0\le |k|\le CK\le CY$, so the endpoint in the $j$-count is absorbed.
\[
 \ll IY\sum_{1\le k\le CK}\left(1+\log\frac{C'K}{k}\right)\sum_{g_0\mid k}\frac1{d(g_0)}
 \ll IYK\sum_{g_0\ge1}\frac1{g_0d(g_0)}\ll Y^3.
\]
The middle inequality follows by writing $k=g_0m$ and summing the logarithm over $m$; the final series converges since $d(g_0)\ge\sqrt{g_0}$.
Each triple and admissible $w_2$ determine $i$ uniquely.
This also bounds all depths with $K$ bounded, and completes the proof.
\end{proof}

\begin{lemma}[Finite integral forms on fixed parents]\label{lem:finite}
Let $d$ be a positive integer in a fixed finite set.
Suppose a full lattice $\Lambda$ in the real normalized ternary space has covolume $1/d$, and $df$ is integral as a quadratic polynomial in a basis of $\Lambda$. If its first Euclidean minimum is at least $s$, $0<s\le1$, there is an integral basis of $\Lambda$ whose real matrix and inverse have norms $O_d(s^{-1})$, and in which $df$ belongs to a fixed finite set of integral ternary quadratic polynomials.
This assertion holds for both rationally split and anisotropic norms, including every real sign chamber.
\end{lemma}
\begin{proof}
If the norm is rationally anisotropic, each nonzero lattice vector has $|f(v)|\ge1/d$, hence length $\ge1/\sqrt d$.
The fixed covolume and Minkowski's second theorem bound all successive minima, so a reduced basis and its inverse are bounded.
Its $df$ coefficients are bounded integers.
This includes the definite chamber.

If the norm is rationally split, apply Lemma~\ref{lem:matrix} to $d\Lambda$, which is norm-integral.
Its enclosing trace-zero endomorphism lattice has covolume $1/2$ in normalized coordinates: the Gram determinant of $ik-j^2$ in the matrix-coordinate integral basis is $1/4$ in absolute value.
Therefore $d\Lambda$ has index $2d^2$ in this larger lattice. In the matrix coordinates furnished by the two-dimensional reduction, there are only finitely many possible sublattices of $\Z^3$ of this index.
Choose once and for all bases of these sublattices.
The physical matrix of each such basis, and its inverse, have norms $O_d(A)$ by the conjugation formula.
Moreover the enclosing lattice contains a nonzero vector of length $O(A^{-1})$ (the upper triangular elementary matrix).
Multiplying it by the index puts it in $d\Lambda$, giving $\lambda_1(\Lambda)\ll_d A^{-1}$.
Thus $A\ll_d s^{-1}$. On dividing the selected basis by $d$, the Gram polynomials $df$ still lie in a finite set, because the change from the matrix-coordinate integral basis comes from the fixed finite list of sublattices.
Their integrality is part of the hypothesis.
This proves the assertion without any classification of indefinite ternary integral forms.
\end{proof}

\section{Arithmetic averages and global counting tails}\label{sec:arithmetic}
\subsection{A six-factor character mean}
Write $t_i=\epsilon_i b_i u_i$ as in Section~\ref{sec:local}, with the complete dyadic and odd nonsimple part in $b_i$, and let $b_*=b_1b_2b_3$.
The $u_i$ are jointly squarefree and coprime to $2b_*$. On a good simple prime $p\mid u_i$ put $\chi_i(p)=(-t_jt_k/p)$.
For upper means we use the bad vector of Section~\ref{sec:local}, allowing nonprimitive triples in an enlargement of the summation boxes when convenient.
For the fixed-cell assertion we may instead freeze an arbitrary finite set $S$ containing two and take each $b_i$ to be the full $S$-part of the corresponding base entry, with arbitrary fixed valuations.
The same proof applies because the $u_i$ are jointly squarefree and coprime to the frozen primes.
Base primitivity at these primes is imposed in the cells. In the fixed-cell assertion the signs of the coordinates are fixed and the unit modulus is chosen sufficiently fine that the raw quaternion signs at $S$ and infinity are constant on the cell (in particular, its $2$-part is divisible by eight). At a good simple prime in row $i$ its Hilbert sign is $(-t_jt_k/p)$: for a prime in row $b$, both arguments of $(-a/b,-c/b)$ have valuation $-1$, and the odd-prime Hilbert symbol formula gives $(-ac/p)$; the other two rows have just one argument of odd valuation.
Thus reciprocity identifies the all-one phase in the proof below with $\epsilon_C$.
For positive $g_0,g_1$ bounded by a fixed constant, set
\[
 W_g(\mathbf u)=\prod_{i,p\mid u_i}(g_0(p)+g_1(p)\chi_i(p)).
\]
We also allow zero values.
All upper bounds for sums of $W_g$ refer to the absolute value of the sum. In the applications to counting, the local weights $g_0(p)\pm g_1(p)$ are nonnegative.
Let $\mathcal L=\log(3X)$ and $\rho=1/100$. We call a box balanced if $u_i\in I_i\subset(Y_i/2,Y_i]$, $Y_i\in[X^{1-2\rho},2X]$, and $b_*\le X^\rho$.

\begin{lemma}[Unified arithmetic estimates]\label{lem:arithmetic}
In balanced boxes the following assertions hold.
\begin{enumerate}[label=(\roman*)]
\item If $|g_j(p)-1|\le C_\eta p^{-\eta}$ for a fixed $\eta>0$ and a fixed constant $C_\eta$, and both weights are bounded, the sum of $W_g$ is $O(\prod_iY_i)$, uniformly in the signed bad vector. In a fixed unit cell modulo $C$, containing all primes of $2b_*$ and divisible by eight, the exact main term is
\[
 \frac{\prod_i |I_i|}{C^3}(P_0(C)+\epsilon_C P_1(C)),\qquad
 P_j(C)=\prod_{p\nmid C}(1-p^{-1})^3(1+3g_j(p)/p),
\]
with error $O_C(X^{-c}\prod_iY_i)$ for some $c>0$ depending only on the weight bounds, $C_\eta$ and $\eta$ (and uniformly in the interval endpoints for fixed cell data).
The unrestricted upper estimate is uniform in the signed bad vector as stated.
Here $\epsilon_C$ is the product of raw quaternion signs at the frozen primes and infinity.
\item If $g_0=1+\vartheta/2$, $g_1=1-\vartheta/2$, with $0\le\vartheta(p)\le1$ an arbitrary function of the good primes, the sum is at most
\begin{equation}\label{eq:damped}
 O\left(\prod_iY_i\,(1+\log\mathcal L)^{9/2}
           \prod_{p\le2X}(1+\vartheta(p)/(2p))^3\right).
\end{equation}
The constant is independent of the choice of $\vartheta$.
\end{enumerate}
\end{lemma}
\begin{proof}
The character expansion and the classification of linked large factors adapt the blocking-set argument of \cite[Sections 7.1--7.4]{CKRS}, building on \cite{CKR}.
Here the three rows have two types each, and we require uniform estimates both for the moving bad part and for a prime-dependent damping mask. We separate the close-to-one weights from the genuinely damped weights.
This gives a power-saving proof of (i) without a logarithmic coefficient truncation.
All coprimality restrictions below are between the six factors or with the fixed excluded primes.

\emph{Common expansion.} Write $u_i=m_{i0}m_{i1}$ with every prime assigned to precisely one factor.
The six factors are odd, jointly squarefree and pairwise coprime.
Their coefficient is a product of the multiplicative weights $g_j(m_{ij})$, with the character factors contributed by the type-one primes.
Split all six factors into classes modulo eight.
For $i<k$, the interaction between $m_{ij}$ and $m_{k\ell}$ before reciprocity is
\[
 \left(\frac{m_{k\ell}}{m_{ij}}\right)^j
 \left(\frac{m_{ij}}{m_{k\ell}}\right)^\ell,
 \qquad j,\ell\in\{0,1\},
\]
where all factors in a nonzero term are coprime.
After reciprocity and fixing residues modulo eight, this is a constant sign when $j=\ell$ and one Jacobi symbol, up to a fixed sign, when $j\ne\ell$.
Factors in the same row do not interact. In other words, the six indices have adjacency matrix
\[
 \begin{pmatrix}0&J_3-I_3\\ J_3-I_3&0\end{pmatrix}
\]
in the order $(10,20,30,11,21,31)$, with $J_3$ the all-one matrix. An edge indicates a linked pair.
The signed bad factors give one-variable characters.
Once four factors are fixed, the two unfixed factors of a linked pair lie in separate intervals and carry independent congruence and coprimality restrictions; the Jacobi symbol vanishes when they are not coprime.
Thus the bilinear estimate of \cite[Lemma 2, (17)]{FI16} applies with all other factors frozen.
For scales $U,V\le 2X$, the estimate, with interval restrictions incorporated in the coefficients, is
\[
 \left|\sum_{m\le U}\sum_{n\le V} A_m B_n\left(\frac{m}{n}\right)\right|
 \ll UV(U^{-1/6}+V^{-1/6})\log^{7/6}(3UV),
 \qquad |A_m|,|B_n|\le1.
\]
Since $U,V\le 2X$, the logarithmic factor is $O(\mathcal L^{7/6})$.
The six dyadic decompositions below therefore cost at most $O(\mathcal L^{6+7/6})$ together with this factor.

\emph{Proof of (i).} Fix $\beta=1/100$ and set $Z=X^\beta$.
For each $\epsilon>0$, bounded prime weights give $|g_j(m)|\ll_\epsilon X^\epsilon$ on factors $m\le2X$ by the elementary divisor bound.
Partition each factor into dyadic intervals, also splitting at $Z$. On each nonempty six-factor box the product of the six enclosing scales is $O(\prod_iY_i)$. If there is a linked pair above $Z$, select one such pair by a fixed ordering of the six indices; the choice is constant on the box.
Freezing four factors, applying the bilinear estimate, and summing the $O(\log^6(3X))$ boxes gives
\[
 O_\epsilon\bigl(\prod_iY_i\,X^{-\beta/6+6\epsilon}\log^{8}(3X)\bigr).
\]
In a fixed cell the two free variables belong to distinct rows.
Since the other factor in each of these rows is fixed and invertible modulo $C$, the two product congruences restrict the free variables separately.
Taking $\epsilon<\beta/100$ saves a fixed power.
Outside these configurations every row has a factor larger than $Z$, since $Y_i/2>Z^2$. If two large factors in different rows have opposite types, or a row has both large, there is a linked large pair.
Hence exactly one factor in each row is large and all three have the same type $j$.
Write the small factors $s_i\le Z$ and their product $V_0$.

Freeze the small factors.
The large factors $n_i=m_{ij}$, of enclosing scales $H_i=Y_i/s_i\ge X^{1-2\rho-\beta}$, now carry three Dirichlet characters of period dividing $Q=8\operatorname{rad}(b_*)V_0$ (or $CV_0$ in a fixed cell). Indeed, the contribution of the small factors to the character of $n_i$, after reciprocity, is $\prod_{k\ne i}(n_i/s_k)$ up to signs fixed modulo eight. If the large type is one, the additional factors are characters with modulus supported on $2b_*$; if it is zero they are constant.
The remaining interactions between large factors are signs fixed modulo eight.
Any coprimality with the excluded factors is a principal-character restriction. If $V_0>1$, a prime of a small factor in row $k$ gives a nonprincipal character in a different row: its exponent in the large variable is one by the differing-type condition, and no other small factor or bad prime can cancel it. It remains nonprincipal on the fixed unit progression because this prime is coprime to $C$.
More explicitly, the relevant row character has a nontrivial Legendre factor at this prime, and no other factor there, apart from the principal coprimality restriction. By the Chinese remainder theorem its sum over a complete period on the fixed progression is zero. In the convolution below, a divisor not coprime to the character modulus contributes zero; a coprime divisor only multiplies the row character by a constant and changes the invertible progression.
Thus the complete-period cancellation also holds after that substitution.
The bounds $Q\ll X^{\rho+3\beta}$, or $Q\ll_C X^{3\beta}$ in a fixed cell, hold without multiplying by the number of residue classes of a bad modulus.

Here is an explicit convolution estimate.
Put $s=1-\min(\eta,1/4)/2\in(1/2,1)$ and let $r(\mathbf d)$ be the three-variable coefficients with local polynomial
\[
 (1+g_j(p)(U_1+U_2+U_3))\prod_{i=1}^3(1-U_i)
\]
at allowed primes, and $\prod_i(1-U_i)$ at excluded primes.
Its weighted absolute norm is
\[
 \sum_{\mathbf d}\frac{|r(\mathbf d)|}{(d_1d_2d_3)^s}\ll_\epsilon X^\epsilon.
\]
Indeed the allowed-prime linear coefficients are $O(p^{-\eta})$ and the remaining terms have total degree at least two, so their absolute Euler product converges. At excluded primes the extra product is bounded by $\prod_{p\mid 2b_*V_0C}(1+p^{-s})^3\ll_\epsilon X^\epsilon$ (use $C=8$ in the unrestricted estimate).
This proves the norm bound directly.
Convolution with three ordinary integer sums recovers the required joint-squarefree weight; twisting by the row characters preserves the bound because the twists are completely multiplicative. On the nonprincipal row the interval sum after convolution is $O(\min(H_i/d_i,Q))$; for the other two rows use $O(H_k/d_k)$, with $d_k\le H_k$.
The former bound also holds in a fixed progression, since the nonprincipal component has modulus coprime to that progression.
Interpolating by $\min(A,Q)\le A^sQ^{1-s}$ gives the error per frozen triple
\[
 O_\epsilon\bigl((\prod H_i)X^\epsilon (Q/H_i)^{1-s}\bigr).
\]
Here $Q/H_i\ll X^{-1+3\rho+4\beta}=X^{-93/100}$, with a fixed-cell constant if needed.
Summation over small factors costs at most $\prod_i\sum_{m\le Z}|g_{1-j}(m)|/m\ll (1+\log X)^3$ relative to $\prod_iY_i$: the close-to-one assumption gives this harmonic bound by expanding the divisor weight $\prod_{p\mid m}(1+C_0p^{-\eta})$.
Thus the entire $V_0>1$ contribution saves a power.
Notice that the product intervals may be arbitrarily short; all errors are relative to the enclosing scales, not their lengths.

When $V_0=1$, the all-zero phase is one and the all-one phase is the product of the raw Hilbert signs at the unfrozen simple primes.
Reciprocity makes the latter equal to $\epsilon_C$ on a fixed cell; in the upper estimate bound the phase by one.
For the latter estimate the ordinary nonnegative divisor majorant gives $O(\prod_iY_i)$.
For a fixed cell use the convolution above with the excluded primes precisely those of $C$.
One can omit terms $d_i$ not coprime to $C$ because the large factors are in invertible residue classes.
For the others the inner integer count is $|I_i|/(Cd_i)+O(1)$.
For $d_i\le Y_i$ the combined floor error is bounded by a constant times
\[
 \frac{\prod_iY_i}{\prod_i d_i}\sum_i(d_i/Y_i)^{1-s};
\]
the same expression controls the omitted main tail with at least one $d_i>Y_i$, using that $(d_i/Y_i)^{1-s}>1$ there.
Absolute summation gives $O_C(\prod_iY_i\,X^{-(1-2\rho)(1-s)})$.
The main factor is $P_j(C)$, as stated.
Combining all errors with a sufficiently small auxiliary $\epsilon$ proves the claimed power saving and the upper mean. In particular one can take any sufficiently small $c$ below $\min(\beta/12,(1-s)/4)$; we do not need to optimize it.

\emph{Proof of (ii).} The common expansion still holds, but the two weights need not tend to one.
Here a logarithmic threshold avoids a polynomial loss from summing all small factors.
If the multiplicative coefficient of any one factor exceeds $\mathcal L^A$, the corresponding $u_i$ has $A_0^{\omega(u_i)}>\mathcal L^A$ for a fixed bound $A_0\ge2$ for the prime weights.
The discarded absolute sum is at most
\[
 \mathcal L^{-A}\sum_{i=1}^3
    \left(\sum_{u_i\le Y_i}(2A_0^2)^{\omega(u_i)}\right)
    \prod_{k\ne i}\left(\sum_{u_k\le Y_k}(2A_0)^{\omega(u_k)}\right).
\]
For a fixed integer $m\ge 2A_0^2$ the elementary $m$-fold divisor bound is $\sum_{n\le H}d_m(n)\ll_m H(1+\log H)^{m-1}$.
Thus the discarded sum is $O(\prod Y_i\mathcal L^{-M-2})$ for any prescribed $M>0$ after choosing $A$.
This truncation is valid even for very short subintervals.

Fix the six classes modulo eight, and divide each variable into dyadic intervals, also splitting at $Z=\mathcal L^D$.
Quadratic reciprocity shows that a pair of unequal types in different rows contributes one Jacobi symbol; equal-type pairs contribute only fixed signs.
The signed bad factors contribute one-variable characters. If two linked factors exceed $Z$, freeze the other four.
Their mutual coprimality is incorporated in the symbol (all factors are odd); every other restriction, including the coefficient truncation, the row product intervals, and the possible fixed congruences, is a one-variable condition. By \cite[Lemma 2, (17)]{FI16} the saving relative to the product of the two enclosing scales is $O((U^{-1/6}+V^{-1/6})\mathcal L^{7/6})$ after dividing the coefficients by their suprema.
Including the frozen weights, the loss is at most $\mathcal L^{6A}$, and the dyadic loss is $O(\mathcal L^6)$.
Nonempty boxes have product of their six scales $O(\prod Y_i)$.
Taking $D>6(6A+M+10)$ discards all linked-large configurations with error $O(\prod Y_i\mathcal L^{-M})$.

Every row must have a large factor, since $Y_i/2>Z^2$ for large $X$. If a row had both factors large, or two rows had large factors of opposite types, a linked-large pair would occur.
Hence precisely two common large types survive.
Restore the original coefficients on these surviving patterns, with the same exceptional-coefficient error.
Write $n_i$ for the large factor, $s_i\le Z$ for its complement, and $V_0=s_1s_2s_3$.

No absolute-convergence assertion for the close-to-one convolution is needed.
After the linked-large estimate, bound both surviving patterns absolutely.
For each of the three large factors its sum is bounded by $(Y_i/s_i)\prod_{p\le2X}(1+\vartheta(p)/(2p))$, by expanding the nonnegative divisor weight.
For the three small factors the harmonic bound is
\[
 \prod_{p\le Z}(1+3/(2p))^3\ll (1+\log\mathcal L)^{9/2}.
\]
The linked-large error is absorbed.
This proves (ii), including prime masks depending on $X$ or an auxiliary integer.
\end{proof}

\subsection{Actual-point upper integrability}
Set $M(t)=\prod_i(T/|t_i|)^{1/2}$, let $q(t)$ be the product of odd simple nonsplit primes, and use the majorant $C_*(\mathbf b)$ from Corollary~\ref{cor:moment}. Define
\[
 K(t)=C_*(\mathbf b)\prod_{i,p\mid u_i}(2\one_{\chi_i(p)=1}+\one_{\chi_i(p)=-1}).
\]
It bounds the number of integral branches.
Write $A_\eta(t)=\prod_{p\mid D}(1+p^{-\eta})$ for fixed $\eta>0$.
Applying Lemma~\ref{lem:arithmetic}(i) with
$g_{0,1}(p)=(1+p^{-\eta})(1\pm p^{-\kappa}/2)$ gives
\begin{equation}\label{eq:uppermean}
 \sum_{X\le T<2X} M(t)K(t)q(t)^{-\kappa}A_\eta(t)\ll_{\kappa,\eta}X^3
 \qquad(\kappa>0).
\end{equation}
Here are the uniform summations.
Divide the three absolute base coordinates into dyadic boxes of upper scales $X_i\le2X$.
Fix $\mathbf b$ and use $Y_i=X_i/b_i$.
The box volume times the angular weight is bounded by
\[
 X^3\frac{C_*(\mathbf b)}{b_*}\prod_i(X_i/X)^{1/2}.
\]
Include the bad-prime part of $A_\eta$ in the displayed majorant.
For the discarded boxes we use a pointwise bound $O_\epsilon(X^\epsilon)$ for the product over simple primes, including the factors of $A_\eta$: it follows from $C^{\omega(|D|)}\ll_\epsilon X^\epsilon$ for $|D|\le(2X)^3$ and any fixed $C$.
The count of the remaining $u_i$ in a box is at most $\prod_i Y_i$ (and zero if any $Y_i<1$).
Thus the moment of Corollary~\ref{cor:moment} and the angular geometric series discard $b_*>X^\rho$ or some $X_i<X^{1-\rho}$ with error $O(X^{3-c})$, with $c>0$. On the remaining boxes Lemma~\ref{lem:arithmetic}(i) applies.
Summing the displayed majorant gives \eqref{eq:uppermean}. In particular, for every fixed $0<\theta<1/2$ the same sum on the union $\min|t_i|<\delta T$, $b_*>L$, $q(t)>Q$ is bounded by
\begin{equation}\label{eq:uppermeantail}
 O_{\kappa,\eta,\theta}(X^3(\delta^{1/2}+L^{-\theta}+Q^{-\kappa/2}+X^{-c})).
\end{equation}
For the last restriction apply $q^{-\kappa}\one_{q>Q}\le Q^{-\kappa/2}q^{-\kappa/2}$ and the full mean.
The constants here do not depend on the fixed cutoffs, and no sum over a growing bad-prime modulus has occurred.

For a nonzero integer $n$ with $-n$ nonsquare, put $\vartheta_n(p)=\one_{(-n/p)\ne1}$, with the Legendre symbol at odd $p$. At a simple prime the allowed branch weight is $2$ if $\chi_i(p)=1$, and $\vartheta_n(p)$ if $\chi_i(p)=-1$, exactly $(1+\vartheta_n(p)/2)+(1-\vartheta_n(p)/2)\chi_i(p)$.
The same summation using Lemma~\ref{lem:arithmetic}(ii) proves the norm-restricted upper mean
\begin{equation}\label{eq:norm}
 S_n(X):=\sum_{\substack{X\le T<2X\\(-n/p)\ne1\ (p\mid q(t))}}M(t)K(t)
 \ll X^3(1+\log\mathcal L)^{9/2}\prod_{p\le2X}(1+\vartheta_n(p)/(2p))^3.
\end{equation}
Taking $\vartheta\equiv1$ gives the unrestricted bound $O(X^3\mathcal L^{3/2}(1+\log\mathcal L)^{9/2})$.
These inequalities use no hypothesis about individual $L$-values.

We record the real-axis argument with its uniformity in the norm parameter, since $n$ can vary with both height variables.
Let $\chi$ be the nonprincipal primitive quadratic character of $\Q(\sqrt{-n})$, with conductor $f\ll 1+|n|$. At odd primes not dividing $n$, $\vartheta_n=(1-\chi)/2$. At the remaining primes its discrepancy from this expression is bounded.
Put $s=1+1/\mathcal L$.
The logarithm of the Euler product in \eqref{eq:norm} is therefore at most
\[
 \frac34\sum_{p\le2X}\frac1p-\frac34\sum_{p\le2X}\frac{\chi(p)}p
       +O\left(1+\sum_{p\mid 2n}\frac1p\right).
\]
The prime harmonic sum is $\log\log(3X)+O(1)$.
The replacement of the second sum by $\sum_p\chi(p)p^{-s}$ costs $O(1)$ uniformly in $\chi$: for $p\le2X$, use $0\le1-p^{-1/\mathcal L}\le(\log p)/\mathcal L$ and $\sum_{p\le2X}(\log p)/p\ll\mathcal L$; for larger primes, partial summation with Chebyshev's bound gives
\[
 \sum_{p>2X}p^{-1-1/\mathcal L}
 \ll 1+\int_{2X}^{\infty}\frac{t^{-1-1/\mathcal L}}{\log t}\,dt\ll1.
\]
The last bound follows by the substitution $v=\log t/\mathcal L$ (bounded $X$ is harmless).
The sum of the higher prime powers in $\log L(s,\chi)$ is absolutely and uniformly bounded.
Also $\exp(O(\sum_{p\mid2n}p^{-1}))\ll (\log(3+|n|))^{C_0}$ for an absolute $C_0$, for instance by the prime harmonic bound up to $2|n|$.
Exponentiating gives
\[
 \prod_{p\le2X}(1+\vartheta_n(p)/(2p))^3
 \ll \mathcal L^{3/4}L(s,\chi)^{-3/4}(\log(3+|n|))^{C_0}.
\]
All factors in $L(s,\chi)$ are positive at real $s>1$.
The quadratic class-number formula gives $L(1,\chi)\gg f^{-1/2}$ effectively: the imaginary case uses the positive integral class number and the bounded number of roots of unity, and in the real case the regulator is bounded below by an absolute positive constant (a real quadratic fundamental unit has absolute value at least the golden ratio in its expanding embedding).
See \cite[Chapter 6]{Davenport25}. Explicitly, if $\epsilon>1$ is the absolute value of a fundamental unit at an expanding embedding, its norm is $\pm1$ and its trace, after changing the unit sign if needed, is the integer $\epsilon\pm\epsilon^{-1}$.
This gives $\epsilon\ge(1+\sqrt5)/2$.
Periodicity and the zero complete sum of $\chi$ give $|\sum_{m\le t}\chi(m)|\le f$.
Differentiating the Dirichlet series on $1\le u\le2$ is justified by partial summation: up to $f$ the absolute sum of $(\log m)m^{-u}$ is $O(\log^2(2f))$, and beyond $f$ the differentiated tail is bounded by $O(f\int_f^\infty (1+2\log t)t^{-u-1}\,dt)=O(1+\log f)$, since the character sum vanishes at $f$.
Hence $|L'(u,\chi)|\ll\log^2(2f)$ uniformly. If $s-1\le c f^{-1/2}/\log^2(2f)$ with sufficiently small absolute $c$, the mean value estimate gives $L(s,\chi)\gg f^{-1/2}$.
Otherwise the Euler product gives $L(s,\chi)\ge\zeta(2s)/\zeta(s)\gg s-1$, and hence $L(s,\chi)^{-1}\ll f^{1/2}\log^2(2f)$.
This establishes the same latter inequality in both ranges, without an exceptional-zero exclusion or any conjectural input.
Hence \eqref{eq:norm} is bounded by
\begin{equation}\label{eq:normeff}
 O\left(X^3\mathcal L^{3/4}(1+\log\mathcal L)^{9/2}
 (1+|n|)^{3/8}(\log(2+|n|))^{C_1}\right).
\end{equation}

\begin{lemma}[Rank-one contribution at small relative height]\label{lem:rank-one}
On each dyadic shell $X\le T<2X$ with $X\le B^{1/3}$, use the norm-integral lattices of Section~\ref{sec:local} and the real covering of Lemma~\ref{lem:real}. On each transported lattice with anisotropic rational norm, consider the subspace spanned by its vectors in the covering ball of radius $CB^{1/3}/X$.
The total number of admissible incidences of height at most $B$ on branches where this subspace has dimension one, summed over all shells with multiplicity, is
\[
 \ll B\mathcal L_B^{3/4}(1+\log\mathcal L_B)^{9/2}
 =o(B\log B),\qquad \mathcal L_B=\log(3B).
\]
\end{lemma}
\begin{proof}
Fix a shell $X\le T<2X$, put $Y=B^{1/3}/X$ and take a transported branch as in the statement.
Choose the primitive generator $e$ of the saturated span; $n=f(e)\ne0$, $|n|\ll Y^2$, and $-n$ is not a square if an admissible point occurs. At each simple nonsplit prime $(-n/p)\ne1$. An original primitive solution $(ue,w_1,w_2)$ gives primitive parameters $(u,w_1,w_2)$, because the original vector is an integral linear combination of these three parameters.
The nonzero norm condition implies $u w_1 w_2\ne0$.
Since $w_1w_2=n u^2$, one has $-w_2/w_1=-n(u/w_1)^2$; hence admissibility on the nonzero-product locus is precisely the nonsquare condition on $-n$ for this rank-one contribution.
For completeness, for each prime let $k=v_p(|n|)$ and $h=v_p(|u|)$. If $h>0$, the primitivity condition forces at least one of $v_p(w_1),v_p(w_2)$ to be zero, so the whole exponent $k+2h$ belongs to the other. If $h=0$, split $k$ arbitrarily between the two coordinates.
Consequently every primitive solution admits a factorization
\[
 |w_1|=d_1s_1^2,\quad |w_2|=d_2s_2^2,\quad
 d_1d_2=|n|,\quad |u|=s_1s_2
\]
with positive integers $d_i,s_i$.
For each divisor pair, $|w_i|=d_i s_i^2\ll Y$ implies $s_i\ll\sqrt{Y/d_i}$.
Counting positive integers in these two intervals (with zero choices if an upper bound is below one) gives
\[
 \#\{(s_1,s_2)\}\ll\sqrt{Y/d_1}\sqrt{Y/d_2}=Y/\sqrt{|n|}.
\] Signs have a bounded multiplicity.
This proves the uniform conic bound $O(Yd(|n|)/\sqrt{|n|})$, in particular $O(Y)$.
For each transported branch in this case the short vectors determine a unique saturated line, and its norm $n$ is fixed, up to the sign of the generator which does not affect $n$. In bounding all these occurrences we may sum over all admissible norms, even if this overcounts a base.
Writing $\mathcal N_1(B;X)$ for the number of these incidences on the shell, we obtain
\[
 \begin{aligned}
 \mathcal N_1(B;X)&\ll Y\sum_{\substack{1\le |n|\le C Y^2\\-n\notin\Q^2}}\frac{d(|n|)}{\sqrt{|n|}}\, S_n(X)\\
 &\ll X^3 Y^{11/4}\mathcal L^{3/4}(1+\log\mathcal L)^{9/2}
              (1+\log(2Y))^{C_1+1},
 \end{aligned}
\]
where the first sum is restricted to $-n$ nonsquare. In the second line use \eqref{eq:normeff}, the inequality $(1+|n|)^{3/8}\ll |n|^{3/8}$, and
$\sum_{m\le H}d(m)m^{-1/8}\ll H^{7/8}\log(2H)$ by partial summation of the elementary divisor sum.
The count $S_n$ already includes the factor $M(t)K(t)$, so no second branch multiplicity is inserted. On dyadic base shells the numbers $Y=B^{1/3}/X$ increase by factors of two when read from the largest base shell backwards and begin in $[1,2)$.
Since $X^3Y^3=B$,
\[
 \sum_{X\le B^{1/3}}Y^{-1/4}(1+\log(2Y))^{C_1+1}\ll_{C_1}1
\]
(the sum is over dyadic $X$).
Replacing $\mathcal L$ by $\mathcal L_B$ proves the claimed rank-one contribution, including the bounded base shells.
\end{proof}

\begin{proposition}[Global tail estimate for admissible points]\label{prop:tail}
Fix $0<\theta<1/2$.
The number of admissible points with $H_0\le B$ failing at least one of
\[
 \min_i|t_i|\ge\delta T,\quad b_*\le L,\quad q(t)\le Q,\quad
 T\le B^{1/(3(1+\lambda))}
\]
is bounded by
\begin{equation}\label{eq:actualtail}
 \ll_\theta B\log(3B)(\delta^{1/2}+L^{-\theta}+Q^{-1/8}+\lambda)
       +O(B\mathcal L_B^{3/4}(1+\log\mathcal L_B)^{9/2}),
 \qquad \mathcal L_B=\log(3B),
\end{equation}
for $0<\delta,\lambda\le1$, $L,Q\ge1$.
The constant is independent of these cutoffs.
\end{proposition}
\begin{proof}
For dyadic $X\le T<2X$ set $Y=B^{1/3}/X\ge1$.
There are $O(M(t)K(t))$ transported integral branches, in balls of radius $O(Y)$, with covolume at least $q(t)/2$.
Count with multiplicity for the upper bound.
For a rationally split form $q(t)=1$, and Lemma~\ref{lem:matrix} gives $O(Y^3)$ admissible solutions per branch. In a division class, take the saturated span of the lattice vectors in the ball.
Their nonzero integral norm implies their length is at least one.
For the rank-two saturated span take two independent vectors realizing the first two minima $\ell_1,\ell_2$.
Their doubled Gram determinant is nonzero: a degenerate restriction to their rational span would have a nonzero rational radical vector of norm zero, contrary to anisotropy. It is an integer divisible by each prime of $q(t)$, since the integral Gram form on the original branch has rank at most one modulo such a prime.
Its absolute value is at most $C\ell_1^2\ell_2^2$ in the normalized Euclidean norm.
Thus $\ell_1\ell_2\gg q(t)^{1/2}$. A reduced basis of the saturated rank-two lattice has coordinate ranges $O(Y/\ell_i)$ (see \cite[Lemma 2.3]{BHBsurfaces} together with Minkowski's second theorem).
Both minima are $O(Y)$, so the factors $1+Y/\ell_i$ are $O(Y/\ell_i)$, and the number of vectors is $O(Y^2q(t)^{-1/2})$.
Each nonzero norm of size $O(Y^2)$ has $O(Y^{1/2})$ signed binary factorizations, so the bound is $O(Y^3q(t)^{-1/4})$. In rank three the original primitive vector is primitive in the branch coordinates.
The five-variable form is the sum of the anisotropic ternary norm and a hyperbolic plane.
Its rational Witt index is one, so no rational projective line lies on it. By \cite[Theorem 1.2]{Comtat36} the count in the reduced-basis box is
\[
 O\left((Y^5/(\ell_1\ell_2\ell_3))^{3/5}\right)
 \ll Y^3 q(t)^{-3/5},
\]
where the $\ell_i$ are successive minima. A reduced integral basis of the full branch gives coordinate bounds $O(Y/\ell_i)$ as above.
Each box scale can be enlarged to at least one without changing these bounds up to constants since all minima are $O(Y)$. Minkowski's second theorem gives $\ell_1\ell_2\ell_3\asymp\operatorname{covol}(\Lambda)\gg q(t)$.
Thus all these occurrences are bounded by the common $O(Y^3q(t)^{-1/4})$. No primitivity claim in a containing superlattice is used.

Rank zero gives no nonzero binary product. Lemma~\ref{lem:rank-one} bounds the total contribution of the rank-one case.
For the other ranks \eqref{eq:uppermeantail} with $\kappa=1/4$ controls the three arithmetic and angular tails.
The endpoint $T>B^{1/(3(1+\lambda))}$ has $O(1+\lambda\log B)$ shells and each contributes $O(B)$ by \eqref{eq:uppermean}.
The geometric $X^{-c}$ errors sum to $O(B)$.
This proves the result.
\end{proof}

\section{Fixed-family quadric counts and overlaps}\label{sec:central}
\subsection{Primitive counting with uniform weights and local tests}
We first isolate the dependence on the weight and on the congruence conditions in the fixed-form count.
All bad-prime exponents are fixed before taking the height limit.

\begin{lemma}[Fixed forms, arbitrary fixed projective tests, and one good prime]\label{lem:weights}
Let $\mathscr F$ be a finite family of integral isotropic nondegenerate quadratic forms in five variables.
Fix a finite set $S$ of primes, including every prime of $2\det F$ for all $F\in\mathscr F$, and bounded exponents for projective residue tests at these primes.
Require primitive vectors at every $p\in S$, even at a prime where there is no other test.
Let $p\notin S$ be an optional good prime (write $p=1$ for no test), and impose any unit-invariant subset of the nonzero zeros modulo $p$ if there is a test.
Suppose $A$ is a real invertible matrix with $\|A\|+\|A^{-1}\|\le L_0$, $L_0\ge2$.
For a fixed smooth physical weight $\phi$ supported in a compact annulus in $\R^5\setminus\{0\}$ and $Y\ge1$, the primitive weighted count with weight $\phi(Au/Y)$ equals
\begin{equation}\label{eq:primitive}
 Y^3\,\sigma_\infty(F;\phi\circ A)\prod_v{}'\sigma_v^{\mathrm{prim,test}}(F)
       +O\left(L_0^{C_2}(1+\log L_0)Y^{5/2+\epsilon}p^{5/2+\epsilon}\right).
\end{equation}
The primed product is over the finite places.
For fixed $\epsilon>0$ the constants and the finite exponent $C_2$ depend only on the family, $S$, exponents and $\phi$, not on the optional prime, its residue subset, the particular fixed residue subsets, or $A$. A finite collection of smooth weights has the same assertion. No varying exponent at a bad prime is allowed.
\end{lemma}
\begin{proof}
We first treat a weight $w$ supported in a fixed compact annulus.
The published \cite[Theorem 4.1]{BL33} is for all integral zeros of an isotropic nondegenerate form in $n\ge5$ variables, with a smooth compactly supported weight on which the gradient is bounded below, and modulus coprime to $2\det F$. At a tested good prime the residue set consists of nonzero zeros and the local density is its cardinality divided by $p^4$.
Its error in our five-variable case is $O_{F,w,\epsilon}(H^{5/2+\epsilon}p^{5/2+\epsilon})$ for $H\ge1$, uniformly in the good prime and its residue subset.
The gradient condition holds on any fixed annulus for every member of a finite nonsingular family.
The empty residue subset is trivial.

For precision about varying weights, choose a compact annulus $K$ slightly larger than the annulus in use, and let $C_K^\infty$ be the Fr\'echet space of smooth functions on $\R^5$ supported in $K$, with the usual derivative seminorms.
Write $C_{F,p,\mathcal D}(H;w)$ for the count of all integral zeros with the optional nonzero residue test $\mathcal D$, and $D_{F,p,\mathcal D}(w)$ for its product of real and finite local densities. (When $p=1$ there is no test.) For fixed $\epsilon>0$ the linear functionals
\[
 E_{F,p,\mathcal D,H}(w)=
 \frac{C_{F,p,\mathcal D}(H;w)-H^3D_{F,p,\mathcal D}(w)}
 {H^{5/2+\epsilon}p^{5/2+\epsilon}}
\]
are continuous on $C_K^\infty$: the count is a finite sum of evaluations and the main term is an integral against a finite measure on $K$.
The displayed theorem bounds them for each fixed nonnegative smooth weight.
Any signed smooth function in this space is the difference of two nonnegative smooth weights supported in a slightly larger fixed annulus: add a sufficiently large multiple of a fixed bump equal to one on $K$.
This gives pointwise boundedness on the entire Fr\'echet space.
The uniform boundedness principle for Fr\'echet spaces therefore gives equicontinuity.
Since the derivative seminorms form an increasing defining family, there are a finite $k$ and a constant $C$ such that
\[
 \sup_{F,p,\mathcal D,H}|E_{F,p,\mathcal D,H}(w)|
 \le C\max_{|\alpha|\le k}\|\partial^\alpha w\|_\infty.
\] This step does not assume that the constants implicit in the published theorem were already uniform in varying weights.

At a fixed prime $\ell\in S$, partition the specified projective classes modulo $\ell^e$ into their disjoint primitive cyclic lines. If no extra condition is imposed use all primitive lines modulo $\ell$.
For a line generated by a primitive residue $r$, its unit-generator set is the difference of the submodules $(\Z/\ell^e\Z)r$ and $\ell(\Z/\ell^e\Z)r$.
Their inverse images are full integral sublattices.
The product of these finite differences over $S$, with summation over the prescribed lines, expresses the tests exactly as a finite signed sum of lattice indicators.
There are only finitely many possible lattices and integral bases, fixed by the prime data.
Substitution of the integral basis $J$ replaces $F$ by $F\circ J$, still isotropic and nondegenerate; all these forms form another finite family. A prime outside $S$ is still good for them because the lattice indices are supported on $S$.
The optional good-prime test transfers by an invertible matrix modulo $p$.
The determinant factors in the real and finite Leray changes of variables cancel by the product formula.
The signed sum of the resulting local integrals is precisely the originally tested measure, since it is the signed sum of the corresponding indicator functions.
This verifies the normalization before imposing the remaining primitivity.

Now apply ordinary M\"obius inversion to the common content $m$ at primes outside $S\cup\{p\}$.
All tests are unchanged under multiplication by such an $m$, a unit at every tested prime.
The lattice indicators used in the fixed-prime signed sum are also unchanged.
For an annular weight at scale $H\ge1$, only $m\ll H$ give nonzero integer vectors.
The terms with $H/m\ge1$ have total error bounded by $O(H^{5/2+\epsilon}p^{5/2+\epsilon})$ times the finite derivative seminorm, by the convergent sum of $m^{-5/2-\epsilon}$.
The remaining $m\asymp H$ contribute $O(H)$ times the sup norm, since the annulus contains only a bounded set of parameter vectors at scale at most one.
The omitted main tail is also $O(H)$: the homogeneity degree of Leray measure is three, and $\sum_{m>cH}m^{-3}=O(H^{-2})$.
The local untested densities for the fixed forms have a convergent product, and the optional good-prime density is bounded uniformly by $1$ (there are $p^4-1$ nonzero zeros in five variables).
The resulting Euler multiplier is $\prod_{\ell\notin S\cup\{p\}}(1-\ell^{-3})$. To verify that this is the primitive density correction, at level $\ell^k$ with $k\ge2$ the imprimitive solutions are $u=\ell v$ with $F(v)\equiv0\pmod{\ell^{k-2}}$.
Each residue of $v$ modulo $\ell^{k-2}$ gives $\ell^5$ residues of $u$ modulo $\ell^k$.
Normalizing by $\ell^{4k}$ and passing to the limit gives $\ell^{-3}$ times the unrestricted local density.
This argument uses the original form before the fixed lattice substitutions; outside $S$ their indices are units.
This argument applies also to each fixed signed lattice term, so the signed sum recovers the tested primitive measure.
All primitive conditions at $S$ were already imposed, not merely those with an extra projective test.

Finally the pulled-back weight is supported between radii $c/L_0$ and $C L_0$ in $u/Y$.
Use a smooth dyadic partition of unity there, with $O(1+\log L_0)$ scales $r\asymp 2^j$ in that interval. At scale $rY$ the annular rescaled weight is $w_r(x)=\phi(rAx)\psi(x)$, with $\psi$ a fixed annular cutoff.
For each fixed lattice substitution $J$ the support of $w_r\circ J$ lies in $J^{-1}\supp\psi$.
These sets lie in one fixed compact annulus since there are only finitely many $J$.
The chain rule gives
\[
 \max_{|\alpha|\le k}\|\partial^\alpha(w_r\circ J)\|_\infty
 \ll_{\phi,\psi,k,J}(1+r\|A\|)^k\ll L_0^{2k}.
\]
The bound is uniform over the finite list of substitutions.
For $rY\ge1$ apply the preceding estimate; for smaller $rY$ the count is bounded by a constant times the sup norm and the main term by a fixed seminorm, and both are absorbed by the claimed error.
The main terms sum to the original real Leray integral by linearity and homogeneity; summing the errors over the dyadic scales gives \eqref{eq:primitive} with, for example, $C_2=2k+3+\lceil\epsilon\rceil$.
Here $k$ is chosen for the enlarged finite family and the common annulus before any shape cutoff is chosen.
\end{proof}

\subsection{Controlled parents and the exceptional-shape estimate}
Fix a finite set of primes $p\le E$ including two, a bound for their valuations, a compact angular region $\min_i|t_i|\ge\delta T$, and finitely many projective congruence tests.
Beyond $E$ retain only unit or simple split bases. At each simple split prime choose one of the two root hyperplanes.
Their Chinese-remainder intersection is an integral parent lattice with basis $A_t$ and $|\det A_t|=D'=\prod_{p>E,p\mid D}p$. No restriction on the parent is imposed at the frozen primes.
Put $d=|D|/D'$ in a finite set.
The normalized parent $P_tA_t\Z^3$ has covolume $1/d$ and $df$ is an integral polynomial on it. In a basis its five-variable equation is $d(F_t(A_tu)-w_1w_2)=0$; its Gram determinant has absolute value $d^3/4$.
Hence every odd $p>E$ is good for this form. An original primitive vector is primitive in the parent parameters; at primes not dividing $D'$ the converse holds. At a simple split prime off the intersection of the two root hyperplanes the root is unique and a ternary coordinate is a unit.
Thus off all such vertices original primitivity holds and there is no overlap.
For the fixed finite tests, the fibre densities are locally constant on sufficiently fine cells: changing nonzero base entries by unit multiples sufficiently close to one changes the coefficients of $F_t$ by unit squares close to one.
Scaling each ternary coordinate by the corresponding root preserves the primitive residue tests; at two take a deeper congruence.

\begin{lemma}[Exceptional parents]\label{lem:rare}
On a dyadic base shell $X_0\le T<2X_0$ the bases admitting a parent with normalized first minimum less than $X_0^{-\xi}$, for fixed $0<\xi<1$, number $O(X_0^{3-\xi})$ for sufficiently large $X_0$.
The constant may depend on the frozen data.
The loss in the formal main term of the central count and in the actual admissible upper count is $O(BX_0^{-\xi/2})$ per shell.
\end{lemma}
\begin{proof}
For large $X_0$, a vector of length $<X_0^{-\xi}$ has zero norm, since $df$ is integer-valued and $d$ is bounded.
Pulling it back to original integer coordinates and dividing by its content gives a primitive null direction $v=(x,y,z)$ with $h=\|v\|_\infty\ll X_0^{1-\xi}$.
The primitive normal to the base plane is $(x^2,z^2,y^2)$, of length $\asymp h^2$.
The rank-two lattice of integer triples in this plane has covolume equal to this length (the normal is primitive). If the vectors in the base box span rank one, at most two of them are primitive; otherwise their successive minima are $O(X_0)$ and the number is $O(X_0^2/h^2)$.
Thus in all cases the number is $O(1+X_0^2/h^2)$.
There are $O(h^2)$ primitive directions of height exactly $h$; summing gives $O(X_0^{3-\xi}+X_0^{3-3\xi})$.
The number of parents per base is $2^{\omega(D')}=O_\epsilon(X_0^\epsilon)$. On the fixed compact angular region, the real weighted density per parent is bounded, and its finite densities are bounded by a constant for the frozen data times $\prod_{p>E}(1-p^{-4})$.
Thus its formal contribution is $O(Y^3)$, where $Y=B^{1/3}/T$.
For the actual admissible upper count, the exceptional parent is rationally split, since it contains a nonzero rational null vector.
Dilate all five coordinates by $d$ to embed it into a norm-integral lattice and preserve the nonsquare condition; Lemma~\ref{lem:matrix} gives $O_d(Y^3)$ even without primitivity.
Since $Y^3\ll B/X_0^3$, taking $\epsilon<\xi/2$ proves the two losses.
For finitely many small shells a fixed-form annular count gives $O(B)$; they do not affect the leading coefficient.
\end{proof}

For later use we record a shape-uniform upper bound on \emph{admissible} points in a fixed parent at any physical relative radius $V\ge1$, with the frozen angular and valuation data. If the rational norm is split, simultaneous dilation of the ternary and binary coordinates by $d$ makes the ternary lattice norm-integral and preserves the nonsquare condition.
Apply Lemma~\ref{lem:matrix} in the enclosing ball of radius $O_{d,\delta}(V)$. If the norm is anisotropic, the lower bound $|df(v)|\ge1$ for nonzero lattice vectors and the fixed covolume give a bounded basis and inverse, as in the proof of Lemma~\ref{lem:finite}.
The corresponding five-variable forms lie in a finite family.
The modulus-one case of \cite[Theorem 4.1]{BL33}, using a fixed smooth majorant on an annulus and dyadic summation down to radius one, gives $O_{d,\delta}(V^3)$ for all integer zeros in the box, not only primitive ones. In either case the constant is independent of the parent shape. At radius $V<1$ no admissible solution is present, since the two integral split coordinates are nonzero.
This bound is used only under fixed arithmetic and angular cutoffs; it does not replace the global upper-tail estimate.

On retained parents, Lemma~\ref{lem:finite} provides a finite family of integral forms and a real basis matrix and inverse of norm $O(X_0^\xi)$.
The angular restriction makes conversion to the physical weight bounded in both directions.
Fix $\lambda>0$, and restrict to $T\le B^{1/(3(1+\lambda))}$, so $Y=B^{1/3}/T\ge T^\lambda$.
Use an even smooth physical weight supported in a fixed compact annulus away from zero, in the variables $(x/(TY),y/(TY),z/(TY),w_1/Y,w_2/Y)$. By Lemma~\ref{lem:weights} the error with one good-prime test $p$ (or $p=1$) is
\begin{equation}\label{eq:centralerror}
 O\big(X_0^{C\xi}(1+\log X_0)Y^{5/2+\epsilon}p^{5/2+\epsilon}\big).
\end{equation}
For $p\le Y^{1/128}$ the exponent of $Y$ in this error is at most $\tfrac52+\epsilon+(\tfrac52+\epsilon)/128$.
Take $\epsilon>0$ small enough that this is $3-\kappa$ with $\kappa>0$.
Since $Y\ge T^\lambda\ge X_0^\lambda$, one has $Y^{-\kappa}\le X_0^{-\lambda\kappa}$.
Choose $\xi>0$ with $C\xi<\lambda\kappa/2$ and absorb the logarithm in a smaller power of $X_0$.
The error is then $O(Y^3 X_0^{-c})$ for some $c>0$.
For a separate divisor-bound exponent $0<\eta<c/4$, the number of parents is $O_\eta(X_0^{3+\eta})$.
Summing over these parents and $O(1+\log X_0)$ possible primes gives $O(BX_0^{-c'})$ per shell, with $c'>0$.
The dyadic sum is $O(B)$. At the frozen primes the parent basis change is invertible modulo every prescribed prime power. At a good simple split prime its determinant factor is exactly canceled by the division of the equation by that prime.
More globally $dF_t(A_tu)-dw_1w_2$ is a unit-sign multiple of the original equation divided by $D'$; the change of variables in Leray measure has factor $|\det A_t|_v/|D'|_v=1$.
The additional real relative scaling of the ternary coordinates by $T$ has determinant $T^3$ and equation factor $T^3$.
These facts identify the weighted fibre density with the original relative-box Leray density; there is no extra determinant multiplier.
The real density depends continuously on the normalized base in compact angular regions by a bounded continuous change to the fixed signature cone.
Hence rectangular approximation is valid in the fixed-cell arithmetic mean.

\subsection{Vertex marks}\label{sec:vertices}
For a simple split prime $p>E$, let $q=p^{-1}$ and denote by $U_p$ the unmarked parent mass and by $V_p$ the nonvertex mass, after integrating over the primitive base. In either parent the norm form is nondegenerate modulo $p$ (its determinant is a unit).
There are $p^4-1$ nonzero zeros of the five-variable form modulo $p$. In the parent above $p\mid a$ write $z=\eta y+pz'$ with $b\eta^2+c\equiv0\pmod p$; the coefficient of $z'$ in the divided equation is a unit times $y$ modulo $p$.
The nonvertex condition $y\ne0$ allows $(p-1)p^3$ solutions.
All nonzero residues lift smoothly.
Thus the primitive density is $1-q^4$, the nonvertex density is $1-q$, and the marked density is $q-q^4$.
Averaging over the base, the three simple rows each have mass $q(1-q)^3$, and half of their unit choices split, compensated by two parents. It follows that
\begin{equation}\label{eq:vertexfactors}
 U_p=(1-q)^3(1-q^4)(1+3q),\quad V_p=(1-q)^3(1-q^4+3q(1-q)),\quad
 r_p=1-V_p/U_p<3p^{-2}.
\end{equation}
We will justify the actual first moment of the marks in Section~\ref{sec:comparison}. We use only a one-sided upper bound for marks on nonzero-product points, not a simultaneous sieve or a bound for all zero-product solutions.
This separation prevents an erroneous use of a divisor bound at norm zero.

\begin{proposition}[Exact simple-prime masses and overlap identity]\label{prop:simple}
Let $p$ be odd and $q=p^{-1}$.
For a primitive base with $v_p(D)=1$, the original primitive fibre density is exactly
\[
 \sigma_p(t)=
 \begin{cases}
  2-q-q^3,&\text{split},\\
  q-q^3,&\text{nonsplit}.
 \end{cases}
\]
In the split case the genuine nonvertex density is $2(1-q)$ and the original primitive vertex density is $q-q^3$. On \emph{each} root parent, the primitive parameter density of the vertex mark is $q-q^4$, of which $q-q^3$ is originally primitive and $q^3-q^4$ is originally imprimitive.
Thus the excess of the sum of the two unmarked parent densities over the genuine original primitive density is exactly
\[
 2(1-q^4)-(2-q-q^3)=(q-q^3)+2(q^3-q^4).
\]
The first term is duplicate originally primitive vertex mass and the second is spurious originally imprimitive mass. In particular the first-moment subtraction in Section~\ref{sec:comparison} removes both kinds of errors, with no implicit independence assumption.
\end{proposition}
\begin{proof}
By symmetry take $a=pA$ with $A,b,c$ units. In the split case, Hensel's lemma gives a unit root of $-c/b$ in $\Z_p$. An invertible linear substitution in $(y,z)$ transforms $bz^2+cy^2$ into a unit multiple of $uv$.
After rescaling a unit the equation is $uv=pA(bc w_1w_2-x^2)$.
The nonvertex points have exactly one of $u,v$ a unit; solving for the other gives density $2(1-q)$, and every such vector is primitive. At the vertex write $u=pU,v=pV$.
Dividing by $p$ gives, modulo $p$, the nonsingular ternary equation $x^2-bc w_1w_2=0$ in the remaining three variables, with $U,V$ free.
Original primitivity is equivalent to $(x,w_1,w_2)\not\equiv0\pmod p$.
There are $p^2-1$ nonzero ternary zeros, all smooth, so the primitive density in the divided variables is $1-q^2$.
The substitution has index $p^2$ and the equation factor is $p$, giving the original density $q(1-q^2)$. In the nonsplit case reduction forces $y,z$ both divisible by $p$; substituting and dividing gives the identical rank-three reduction, primitivity condition and index factor.
This proves both exact original densities.

In a root parent the change of variables has index $p$ and equation factor $p$, hence preserves local Leray measure.
Its vertex sublattice is the common intersection of the two parents, so every originally primitive vertex point is present on both and its density on either is $q-q^3$.
Parameter primitivity at the good prime is a weaker condition at the vertex.
Its total marked density is $q-q^4$ by the nondegenerate five-variable count and the nonvertex count immediately above.
Subtraction leaves $q^3-q^4$, which is exactly the originally imprimitive part. Alternatively, in root coordinates $z=\eta y+pz'$, original imprimitive vectors at the marked prime have $x=y=w_1=w_2=0$ modulo $p$ while parameter primitivity forces $z'\ne0$.
These $p-1$ smooth zeros have density $(p-1)/p^4=q^3-q^4$.
The two parent counts, the original primitive count and their difference now follow.
All densities used here come from smooth nonzero residue classes after the indicated divisions, so no limiting approximation on a singular residue class is used.
\end{proof}

\begin{remark}[Finite-modulus checks]\label{rem:finite-density-check}
As an auxiliary check, for $p\in\{3,5,7,11\}$ and $k\in\{2,3\}$ we evaluated the primitive count modulo $p^k$ for the five base triples $(p,1,1),(p,1,2),(2p,1,1),(1,p,1),(1,1,p)$.
The calculation used the cyclic convolution of the three residue histograms of $ax^2,cy^2,bz^2$ and the residue histogram of $D w_1w_2$; the dot product counts all solutions.
Repeating the calculation with each of the five variables restricted to multiples of $p$ and subtracting imposes original primitivity directly, without using the local density formula.
Dividing by $p^{4k}$ gave the exact value in Proposition~\ref{prop:simple} in all 40 cases. Independently, with $a=p,b=1,c=-1$, the root substitution $z=y+pz'$ gives the reduced parent equation $x^2+2yz'+w_1w_2=0$ modulo $p$.
For $p=3,5,7,11,13$, enumeration of all five-variable residues gives respectively $p^4-1$, $p^3-1$, $p^3-p$, and $p-1$ for the primitive unmarked count, primitive marked count, originally primitive marked count, and originally imprimitive marked count.
These finite checks are not inputs to the proof.
\end{remark}

\section{The leading constant by finite-parity exhaustion}\label{sec:comparison}
\subsection{Local mass exhaustion and parity}
We use the natural-height canonical measure with the normalization in Proposition~\ref{prop:torsor}.
The following observation avoids a full quaternion-class mass decomposition in the scalar proof. At every odd prime the unit-base mass is $(1-p^{-1})^3(1-p^{-4})$. On a simple split row, the genuine nonvertex mass is given by Section~\ref{sec:vertices}. On a simple nonsplit row the congruence forces two ternary coordinates to be divisible by $p$. In their divided coordinates the rank-three norm equation modulo $p$ has $p^2-1$ nonzero zeros in the remaining ternary-square and two split coordinates; the two divided coordinates are free.
Original primitivity excludes the zero in those three coordinates.
They are smooth zeros.
The index of this substitution is $p^2$ and the equation factor is $p$, so its original primitive fibre density is $p^{-1}(1-p^{-2})$.
The integrated simple nonsplit mass is therefore $O(p^{-2})$. In the split case Proposition~\ref{prop:simple} gives the exact discarded vertex density $p^{-1}-p^{-3}$ on that row, hence again $O(p^{-2})$ after base integration.
The full integrated simple-row contribution, without the nonvertex restriction, is $3p^{-1}(1-p^{-1})^3(1-p^{-3})$: the average of the two exact fibre densities is $1-p^{-3}$.
This is a check on the finite-place exhaustion independent of the unmarked parent comparison.
For total valuation $J\ge2$, the bound of Corollary~\ref{cor:moment} gives
\[
 \sum_{J\ge2}O((J+1)^4p^{-J+\lfloor(J-2)/2\rfloor})=O(p^{-2}).
\]
Consequently the genuine local unit-or-simple-split-nonvertex mass $V_p$ is $1+O(p^{-2})$, and the difference between it and the full local mass is $O(p^{-2})$.
These bounds require neither the exact signed division integral nor its closed Euler factor.

We also check that this product measure represents the restricted smooth adelic measure, rather than an inadvertently larger product of local spaces. At all sufficiently large odd primes a unit-base primitive fibre reduces smoothly on the total space except possibly when the split coordinate pair vanishes in the contracted chart; the latter pair has relative mass $O(p^{-2})$, since imposing $w_1=w_2=0$ leaves a rank-three nondegenerate ternary equation modulo $p$ with $p^2-1$ nonzero zeros. On the simple split nonvertex region the projection is relatively smooth, and the same pair of zero conditions costs $p^{-2}$ relative to that region, by the free-coordinate calculation of Section~\ref{sec:vertices}.
The remaining bad strata have total mass $O(p^{-2})$ as just shown.
Thus the sum of the masses failing smooth integral reduction at these primes converges.
The product measure is supported on the restricted smooth adelic space up to a null set, by the elementary first Borel--Cantelli lemma. In particular imposing or ignoring a finite number of exceptional charts at infinity or at fixed primes does not affect this conclusion.
The real measure is finite: under the relative scaling and $P_t$, the original real fibre residue is the Leray measure for $f(v)-w_1w_2$ (the two determinant factors cancel). On the physical box with $|w_i|\le1$ the ternary vector lies in $O(M(t))$ bounded balls after norm-preserving transformations by Lemma~\ref{lem:real}; each contributes a uniformly bounded Leray integral on the fixed nondegenerate five-variable cone, including the origin by homogeneity of degree three.
Thus the real density is $O(M(t))$, integrable against normalized base coordinates on the unit cube because $M(t)\le\prod_i |t_i|^{-1/2}$ there; at any fixed prime finiteness follows from Proposition~\ref{prop:density} and its convergent local valuation series.
Denote the full finite positive measure by $\mu_{\rm all}$.
The raw quaternion sign at every sufficiently large prime is $+1$ on the unit-or-simple-split-nonvertex region.
The raw signs therefore have only finitely many negative values almost everywhere.
The normalized Brauer sign differs at two places by the constant quaternion, whose global product is one.
The Brauer-compatible measure is exactly the restriction of $\mu_{\rm all}$ to even total raw parity; write its mass as $\mathcal T_{\Br}$.
This mass is positive by a rational point, a compatible positive local neighborhood at a fixed set of primes and the positive convergent product of the other $V_p$.

For fixed $E$ let $\mathcal R_E$ be the subset of the Brauer--Manin set where, at every odd $p>E$, the base is a unit base or a simple split base with a nonvertex fibre point.
Impose in addition a fixed angular cutoff and bounded base valuations at the frozen primes.
The parity condition on this region is a finite condition at the frozen primes and infinity. In the count, relax the nonvertex conditions initially, while retaining the unit-or-simple-split base conditions.
Decompose the frozen data into finitely many disjoint cells of signs, valuations and sufficiently fine unit residues (with further fixed projective tests if desired).
The fixed-cell mean of Lemma~\ref{lem:arithmetic}(i) has multiplier $1+\epsilon_C$, equal to two on compatible cells and zero otherwise.
More precisely there are no rational bases of odd frozen parity satisfying all the outside simple split conditions, by reciprocity.
Only the even cells are needed.
The primitive fibre mean on an unmarked parent is $1-p^{-4}$ outside $E$.
Let $\mathcal P^+$ be the formal product mass with $U_p$ outside $E$ and $\mathcal P^-$ the genuine restricted mass with $V_p$.
Both are formed with the same fixed angular, valuation, congruence and parity conditions. If a physical weight $\phi$ is used, their real factors include $W_\phi$ of \eqref{eq:radial-weight}; in that case write $\mathcal P^\pm(\phi)$ and otherwise omit the argument for the unit-cube weight.
The same frozen real and finite factors occur on both sides. In particular
\begin{equation}\label{eq:paritymass}
 \mathcal P^+=\mathcal P^-\prod_{p>E}U_p/V_p,
 \qquad 1\le\prod_{p>E}U_p/V_p\le1+O(E^{-1}).
\end{equation}
This holds on any finite union of compatible frozen cells, with any fixed tested weight at those places.
The constant is independent of the other cutoffs, since the ratio is the same on every cell.
The identity is only a comparison of formal masses. It does not compare actual counts multiplicatively.

\subsection{Unmarked incidences and the upper coefficient}
We record precisely the unmarked primitive incidence count on these cells. In this paragraph the parents are restricted to the nonexceptional ones of Lemma~\ref{lem:rare}; a vector is counted on each such parent on which it is primitive in the parameter coordinates and meets the fixed tests.
The unit-cube indicator may be replaced by an even smooth weight $\phi$ on a compact annulus.
Let $a_\phi(t)$ denote the sum of the corresponding real-times-finite fibre densities over \emph{all} parents, without any vertex tests outside $E$.

For a fixed signed valuation vector $(b_1,b_2,b_3)$ and unit classes $u_i\equiv r_i\pmod C$, the main term in Lemma~\ref{lem:arithmetic}(i) is the Euclidean volume of the box in the original $t$-coordinates multiplied by $1/(b_*C^3)$ and by the Euler factor $P_0(C)+\epsilon_CP_1(C)$.
The factor $1/(b_*C^3)$ is exactly the product Haar mass of the corresponding affine base cell at the frozen primes: multiplication by $b_i$ contributes $\prod_{p\mid C}|b_i|_p=b_i^{-1}$, and the unit congruence contributes $1/C$ in each row.
Base primitivity has already been imposed in the cell.
The finite fibre factors at those primes are the original primitive densities, including the fixed projective tests.
Outside $E$, $g_0=g_1=1$ accounts for the two roots on each simple split prime, and the parameter primitive fibre factor is $1-p^{-4}$.
Thus the outside Euler factor is precisely $U_p$.
The parent substitution preserves Leray density, as proved in Section~\ref{sec:central}, and the two primitive projective quotients cancel against the two Picard convergence factors at finite places.

At infinity rectangular approximation on each fixed compact angular region is valid by continuity of the weighted fibre densities.
The base origin causes no loss in the limit: the positive shell mean is $O(X^3)$ on the fixed region, so shells of radius at most $\eta X$ have total contribution $O(\eta^3X^3)$.
With the base sign fixed and both fibre signs retained, Proposition~\ref{prop:torsor} and \eqref{eq:radial-weight} give the ratio $2/9$ of affine to projective integrals.
The two compatible reciprocity phases contribute an additional factor of two. Consequently
\begin{equation}\label{eq:parent-coeff-mean}
 A_\phi(X):=\sum_{T\le X}a_\phi(t)
   =\frac49\mathcal P^+(\phi)X^3+o(X^3).
\end{equation}
The fixed real or finite tests are included throughout this identity.

Put $Z_B=B^{1/(3(1+\lambda))}$ and let $I_\phi(B;\lambda)$ denote the unmarked primitive parameter incidence count just described, divided by two to identify the overall fibre sign, for $T\le Z_B$. Lemmas~\ref{lem:weights} and~\ref{lem:rare}, together with \eqref{eq:centralerror}, give
\[
 I_\phi(B;\lambda)=\frac B2\sum_{T\le Z_B}\frac{a_\phi(t)}{T^3}+O(B).
\]
Here the omission of the exceptional parents in the count is essential; their omitted \emph{formal} density contributes $O(B)$ by the power-saving shell bound. We make no estimate for the unrestricted unmarked count on those parents.
Partial summation of \eqref{eq:parent-coeff-mean} yields
\[
 \sum_{T\le Z_B}T^{-3}a_\phi(t)
  =\frac43\mathcal P^+(\phi)\log Z_B+o(\log Z_B),
\]
whence
\begin{equation}\label{eq:unmarked}
 I_\phi(B;\lambda)=\frac{2}{9(1+\lambda)}\mathcal P^+(\phi)B\log B+o(B\log B).
\end{equation}
The little-oh term is for fixed frozen data, $\phi$ and $\lambda>0$.
This computation includes the fibre sign quotient exactly once.

For the upper coefficient fix the four cutoffs of Proposition~\ref{prop:tail} and then $E>\max(2,L,Q)$.
Every retained base is unit or simple split at the remaining primes.
Use the unmarked count on these even cells, with a smooth majorant of the physical cube outside a small inner cube of radius $h$, and supported in the cube of radius $1+h$.
The discarded inner cube contributes $O(h^3B\log(3B))$ for fixed frozen cutoffs by the uniform admissible per-parent bound and the positive fixed-cell branch mean; if its physical radius times $Y_t$ is less than one there are no nonzero binary pairs.
The formal mass $\mathcal P^+(\phi)$ of a majorant with $0\le\phi\le1$ is at most $(1+h)^3\mathcal P^+$ by \eqref{eq:radial-weight}, and the rare actual admissible points on exceptional parents cost $O(B)$ as above.
All other points, including vertex points or points appearing on several parents, are allowed in the upper comparison.
After the height limit and $h\downarrow0$, \eqref{eq:unmarked}--\eqref{eq:paritymass} give
\[
 \limsup_{B\to\infty}\frac{N_{\rm retained}(B)}{B\log B}
 \le \frac{2\mathcal T_{\Br}}9(1+O(E^{-1})).
\]
First increase $E$ after taking the height limit for each fixed $E$, then exhaust the four cutoffs using \eqref{eq:actualtail}.
The total limsup is at most $2\mathcal T_{\Br}/9$.

\subsection{Finite-place avoidance of thin sets}\label{sec:thin-avoidance}
The following observation is used both for the lower coefficient and for restricted approximation. It does not require the height asymptotic.
\begin{lemma}[Fixed congruence avoidance]\label{lem:thin-avoidance}
Let $\Xi\subset X(\Q)$ be thin and let $S_0$ be any finite set of places.
For each thin constituent one can find arbitrarily large good odd primes outside $S_0$ and a set of smooth unit-base residues with $w_1w_2\ne0$ whose inverse image in $U(\Q_p)$ contains no point of that constituent.
The relative local mass of these sets is bounded below by a positive constant depending only on the constituent. In particular, for every $\epsilon>0$ there is a finite disjoint union $\mathcal C$ of congruence cylinders at primes outside $S_0$ such that
\[
 \mathcal C\cap\Xi=\varnothing\quad\text{on rational points},\qquad
 \mu_{\rm all}(\mathcal C^c)<\epsilon.
\]
The avoidance neighborhoods for the individual constituents may be taken in the smooth integral locus with zero normalized Brauer evaluation.
\end{lemma}
\begin{proof}
Work on the dense rational chart $b=w_1=1$, with the base coordinates and the binary product nonzero.
Its complement can be added to the proper closed constituents.
For a dominant generically finite cover of degree greater than one, normalize the target in the function field of the source.
After shrinking to a nonempty open of the chart this gives a finite \'etale cover; the rational images from the original cover there lift to this finite cover. To see the last assertion one may first restrict to the common dense open on which the source and the normalization are birationally identified, and discard the closure of the image of its complement, which is proper by generic finiteness and the dimension bound.
Shrinking further and spreading out yields the same finite \'etale morphism at every sufficiently large good prime. If the source function field has nontrivial algebraic constants, its normal open has no rational points, so only a proper closed constituent remains.
Otherwise the geometric monodromy acts transitively on the sheets. A transitive permutation group of degree greater than one has a derangement: the average fixed-point count is one, whereas the identity fixes more than one point. At arbitrarily large good primes splitting the constant field of the Galois closure, finite-field Chebotarev and Lang--Weil therefore give a positive proportion, bounded away from zero, of chart residues with no lift (cf.~\cite[Section 9.1]{CKRS} and \cite{BL33}). A rational point reducing to such a residue cannot be in the cover image, by the valuative criterion for finiteness on this open.
For a proper closed constituent choose instead residues outside its closure, using Lang--Weil.

The dense unit-base chart with nonzero binary product has relative mass $1-O(p^{-1})$ at these primes, by the local estimates above and the smooth unit-base count. On its smooth projective residue classes the local measure is a constant multiple of counting measure, by the primitive quotient disintegration.
Thus the relative local mass of the avoidance set is at least some $c>0$ for all sufficiently large primes in the chosen sequence.
These residues have smooth integral lifts and zero normalized Brauer evaluation.
For each constituent take distinct primes from its sequence, also avoiding $S_0$ and the primes chosen for previous constituents. If the number used is $m$, the cylinder in which all its avoidance tests fail has mass at most $\mathcal T_{\rm all}(1-c)^m$, since $\mu_{\rm all}$ is the unconditioned product measure.
Make the sum of these bounds less than $\epsilon$.
The union over constituents of the possible-image cylinders contains the thin set on rational points; its complement is a finite union of congruence cylinders, which can be made disjoint by refinement.
This proves the lemma. No independence after conditioning on Brauer parity is used.
\end{proof}

\subsection{A first-moment bound for overlaps}
Fix $E$, the angular and valuation cutoffs, the even frozen cells and $\lambda>0$ as in the unmarked count. We may use any finite union of these cells.
Let $0\le\phi\le1$ be an even smooth weight supported in the physical unit cube away from zero.
Use the same division by two for the fibre sign as in $I_\phi$.
For $p>E$, let $M_p(B)$ count these weighted incidences on nonexceptional parents with $p\mid D'$ and a vertex mark at $p$.
Let $M_p^\times(B)$ impose in addition $w_1w_2\ne0$. Write
\[
 c_\phi=\frac{2}{9(1+\lambda)}\mathcal P^+(\phi).
\]
Here all local tests used to define $c_\phi$ are kept fixed in the marked sums.

\begin{proposition}[First moment of the vertex marks]\label{prop:marks}
For a sufficiently small fixed shape exponent $\xi>0$ one has
\[
 \limsup_{B\to\infty}
 \frac{\sum_{p>E}M_p^\times(B)}{B\log B}
 \le c_\phi\sum_{p>E}r_p
 \ll \mathcal T_{\Br}/E,
 \qquad r_p=1-V_p/U_p.
\]
The last implied constant is independent of the frozen tests, the other cutoffs and $\phi$.
\end{proposition}
\begin{proof}
\emph{Fixed primes.}
For a fixed $p>E$ refine the base cells modulo $p^2$ to separate the unit bases from the simple split rows.
Keep the two root parents at $p$ on the split rows.
The raw sign is $+1$ throughout, so the refinement preserves the compatible reciprocity phase in Lemma~\ref{lem:arithmetic}.
There is no mark on unit bases. Proposition~\ref{prop:simple} gives the marked density $p^{-1}-p^{-4}$ on each root parent.
Half the unit pairs split, and there are two roots.
Thus the local factor $U_p$ in the unmarked mean is replaced by
\[
 3p^{-1}(1-p^{-1})^3(p^{-1}-p^{-4})=U_p-V_p.
\]
The mark is a projective residue test in the parent parameters, so Lemma~\ref{lem:weights} applies.
The omitted formal density on exceptional parents is bounded by the corresponding unmarked loss in Lemma~\ref{lem:rare}.
Repeating the partial summation in \eqref{eq:unmarked} now gives
\[
 \lim_{B\to\infty}\frac{M_p(B)}{B\log B}=c_\phi r_p .
\]
Consequently the normalized upper limit for $\sum_{E<p\le K}M_p^\times(B)$ is at most $c_\phi\sum_{E<p\le K}r_p$ for each fixed $K>E$.

\emph{Primes $K<p\le Y_t^{a_0}$.}
Put $Y_t=B^{1/3}/T$ and $a_0=1/128$.
The density ratio at a marked prime on a given parent is $(p^{-1}-p^{-4})/(1-p^{-4})\ll p^{-1}$.
The total main term per parent in this range is bounded, with frozen data fixed, by a constant times
\[
 Y_t^3\sum_{\substack{p\mid D'\\p>K}}p^{-1}
 \le Y_t^3 K^{-1/4}\prod_{p\mid D'}(1+p^{-3/4}).
\]
Indeed $p^{-1}\le K^{-1/4}p^{-3/4}$ for $p>K$.
Apply the positive mean of Lemma~\ref{lem:arithmetic}(i) with $g_0=g_1=1+p^{-3/4}$.
The sum over parents on a shell $X\le T<2X$ is $O(BK^{-1/4})$.
The errors in \eqref{eq:centralerror} sum to $O(B)$ over all shells, since a given parent has only $O(1+\log X)$ primes dividing $D'$.

\emph{Primes $p>\max(K,Y_t^{a_0})$.}
The vertex mark is a nonzero linear congruence in the three ternary parameters.
Solving for one coordinate bounds the number of triples in a box of radius $P\asymp X^\xi Y_t$ by $O(P^3/p+P^2)$.
Each triple determines $w_1w_2$, of absolute value $O(Y_t^2)$. We use $M_p^\times$ here, so this product has $O_\epsilon(Y_t^\epsilon)$ signed factorizations.
Summing over possible primes on the parent and dividing by $Y_t^3$ gives an upper bound
\[
 \ll_\epsilon (1+\log X)
 \left(X^{3\xi}Y_t^{\epsilon-a_0}+X^{2\xi}Y_t^{\epsilon-1}\right).
\]
Take $0<\epsilon<a_0/2$ and decrease $\xi$ if needed so that $3\xi<\lambda a_0/4$ and the saving in \eqref{eq:centralerror} holds.
Since $Y_t\ge X^\lambda$, both terms save a fixed power of $X$.
The bound $O_\eta(X^{3+\eta})$ for the number of parents, with $\eta$ smaller than this saving, gives $O(BX^{-c})$ on the shell for some $c>0$.

\emph{Order of limits.}
The small-prime main terms above $K$ sum to $O(B\log(3B)K^{-1/4})$ and the remaining errors to $O(B)$. Thus, with all frozen data denoted by $\mathscr D$, the normalized upper limit is at most
\[
 c_\phi\sum_{E<p\le K}r_p+O_{\mathscr D,\lambda,\phi}(K^{-1/4}).
\]
Let $K\to\infty$ before varying $\mathscr D$. By \eqref{eq:radial-weight}, $W_\phi\le1$, so \eqref{eq:paritymass} gives $\mathcal P^+(\phi)\le(1+O(E^{-1}))\mathcal T_{\Br}$.
The bound $r_p<3p^{-2}$ proves the final uniform estimate.
\end{proof}

\subsection{Matching the lower coefficient}
Fix a thin set $\Omega$ and apply Lemma~\ref{lem:thin-avoidance} to the union of $\Theta_5$, $\Omega$ and the complement of the dense chart.
Given $\epsilon>0$, choose an avoidance cylinder union $\mathcal C$ whose complement has unconditioned mass less than $\epsilon$.
Its complement therefore also has Brauer--Manin mass less than $\epsilon$.

Choose $E$ containing all primes used for avoidance.
Impose $\mathcal C$ on the even frozen cells, with bounded base valuations and the compact angular cutoff. At $p>E$ retain unit or simple split bases, initially allowing all vertices.
Use the weights of Proposition~\ref{prop:marks} as minorants of the cube.
Every counted vector has a rational image outside $\Theta_5\cup\Omega$, in particular with $w_1w_2\ne0$.
Any extra common content in the original coordinates is a unit at the frozen primes by the primitive tests there, so passing to the rational image preserves avoidance.
Removing marked incidences costs at most $\sum_{p>E}M_p^\times(B)$. By \eqref{eq:unmarked} and Proposition~\ref{prop:marks}, the normalized lower limit for the remaining incidences is at least
\[
 \frac{2}{9(1+\lambda)}\mathcal P^-(\phi)
 -O(\mathcal T_{\Br}/E).
\]
Here we used $\mathcal P^+(\phi)\ge\mathcal P^-(\phi)$.

Off all vertex failures the surviving vector is primitive in the original coordinates: outside the parent primes this follows from invertibility, and at each simple split parent prime the nonvertex condition forces an original unit coordinate. It belongs to a unique root parent at every such prime.
After identifying the two fibre signs as in $I_\phi$, each surviving admissible rational point occurs at most once; its weight is at most one.
The resulting weighted count is therefore a lower bound for the number of distinct projective points.
With $E$ fixed, exhaust the valuation bounds, angular regions and smooth minorants.
The uniform loss in Proposition~\ref{prop:marks} remains $O(\mathcal T_{\Br}/E)$.
The region $\mathcal R_E$ exhausts the compatible adelic space up to a null set as $E\to\infty$, by the summable local losses.
Since $\mathcal C$ excludes mass at most $\epsilon$, we obtain
\[
 \liminf_{B\to\infty}\frac{N_{X\setminus(\Theta_5\cup\Omega),H_0}(B)}{B\log B}
 \ge \frac{2}{9(1+\lambda)}(\mathcal T_{\Br}-\epsilon).
\]
Letting $\lambda$ and $\epsilon$ tend to zero gives the desired lower bound.

\begin{theorem}[Direct finite-parity scalar comparison]\label{thm:scalar}
For every fixed thin set $\Omega\subset X(\Q)$ we have
\[
 N_{X_5\setminus(\Theta_5\cup\Omega),H_0}(B)
   =\frac29\mathcal T_{\Br}B\log B+o(B\log B).
\]
Let $\mathcal D$ be a cylinder in $\prod_v X(\Q_v)$ with $\tau_{H_0}^{\Br}$-null boundary.
Let $\mathcal A$ be either the entire adelic space or the locus on the nondegenerate base where the local signs of $(-a/b,-c/b)$ agree at every place with those of a fixed quaternion algebra over $\Q$. Then
\[
 \lim_{B\to\infty}\frac{1}{B\log B}
 \sum_{\substack{P\in X(\Q)\setminus(\Theta_5\cup\Omega)\\H_0(P)\le B}}
 \one_{\mathcal D\cap\mathcal A}(P)
 =\frac29\tau_{H_0}^{\Br}(\mathcal D\cap\mathcal A).
\]
\end{theorem}
\begin{proof}
The preceding upper and lower comparisons prove Theorem~\ref{thm:main}, including the finiteness and positivity of its coefficient.
For a cylinder, restrict the even-cell lower proof to the fixed tests of that cylinder.
Here is a precise real-weight justification. On a fixed compact angular region with one base sign and with physical fibre vector $z=(v/T,w_1,w_2)/Y$ in a compact annulus, the projective point is given by the continuous map
\[
 (t/T,z)\longmapsto [z_1:z_2:z_3:(t/T)z_4:(t/T)z_5].
\]
Its value is invariant under the overall fibre sign.
The inverse image of an open real projective test is open in this compact parameter region.
Nonnegative continuous minorants supported there can be approximated from below, up to arbitrarily small mass loss, by finite sums on disjoint base angular cells with even smooth fibre minorants.
Indeed use uniform continuity on compact subsets, a finite sufficiently fine base partition with measure-zero boundaries, and smooth fibre approximations on the annulus; shrink the supports first to stay in the open test.
The real Leray integrals are uniformly bounded on the retained angular region, so this approximation can be passed through the finite-cell mean.
The same argument with complementary tests handles continuity sets.
Fixed finite-place tests are pulled back to primitive projective residue classes in the two torsor charts by further freezing the base residues.
This proves the lower comparison for such mixed base--fibre tests, not only for tests depending separately on the base and the relative height.
The discarded untested vertex loss is still $O(E^{-1})$.
For the height bands below we take differences of the two unmarked counts before applying Proposition~\ref{prop:marks} to bound the loss on the entire cap.
For a fixed quaternion algebra over $\Q$, use its local Hilbert signs, which determine its isomorphism class by the local-global classification \cite{Voight18}. On the dense base chart these signs are those of $(-a/b,-c/b)$ before subtraction of the constant class.
Choose $E$ containing its finite ramified primes, impose its signs in the frozen cells, and apply the same lower proof; the measure exhaustion is valid by inclusion and the summable exceptional masses.
Finite addition and the complementary-test upper bound described below yield the stated joint law. To see the matching upper bound, approximate the complement of $\mathcal D$ from within up to null boundary by disjoint continuity cylinders. If a class is prescribed, also take a finite collection of other classes on $\mathcal D$.
These lower bounds are disjoint.
Almost every compatible point has only finitely many negative signs, with even parity, so the classification of quaternion algebras exhausts the compatible mass as the finite collection increases.
Subtracting from the total limit gives the upper bound even when the specified mass is zero.
\end{proof}

\subsection{Qualitative distribution and a fixed change of metric}
Regard the rational points as lying in the compact product $\prod_v X(\Q_v)$.
Extend the finite Brauer--Manin measure by zero outside the smooth locus.
Divide all counts by $B\log B$ (not by the total count); the limiting total mass is $2\mathcal T_{\Br}/9$.
For $0\le a<b\le1/3$, intersect a cylinder with the logarithmic base-height band $a\le \log T/\log B\le b$.
Write $s_\lambda=1/(3(1+\lambda))$.
For $0<u\le s_\lambda$ partial summation of \eqref{eq:parent-coeff-mean} at $B^u$ gives the unmarked coefficient $(2/3)u\mathcal P^+(\phi)$. A fixed base shell contributes $O(B)$, so the bottom endpoint $u=0$ and the choice of strict or weak inequalities at either endpoint have no effect on the limit.
Subtracting at $\min(b,s_\lambda)$ and $\min(a,s_\lambda)$ gives the truncated band length as a factor.
After removing the marks and exhausting the cells as above, let $\lambda\downarrow0$ to recover the length $b-a$.
This gives the lower coefficient $(2/3)(b-a)$ times the restricted mass.
For the complement of any continuity cylinder or band, approximate from within by finitely many disjoint continuity cylinders and bands.
Positivity and the total mass limit then give the matching upper limit.
The cylinder algebra with real continuity sets determines weak convergence on the compact product; for the general relation between height counts and adelic equidistribution, see \cite{PeyreAdelic}.
Prescribing finitely many quaternion classes and then exhausting the class mass gives the corresponding joint law with the discrete discriminant variable. In fact the even raw sign pattern is almost surely finite, so the class masses sum to the full compatible mass.
For any $\epsilon>0$, a finite collection of classes has complement of limiting mass at most $\epsilon$; the lower bounds for those classes and the total limit give actual tightness in the class variable.
This yields total variation convergence of its marginal distribution.
Finally the height deficiency $\log(B/H_0)/\log B$ is nonnegative and converges in probability to zero: the mass with $H_0\le B^{1-\eta}$ is $o(B\log B)$ by the scalar asymptotic.
Since $H_0=T^3R^3$, the logarithmic base and relative-height law lies on $u+v=1/3$.

Let $H$ be a fixed continuous adelic anticanonical height on $X$ with ratio $r=H/H_0$ extending as a strictly positive continuous function to the compact projective adelic product (in particular a metric differing from the standard one at finitely many places).
The ratio is bounded above and below.
Choose a finite partition into continuity sets on which the oscillation of $r$ is arbitrarily small, using uniform continuity and regularity of the finite limit measure. On each partition element squeeze its height count between the natural-height counts with budgets $B/\sup r$ and $B/\inf r$.
For fixed positive $c$, $(cB)\log(cB)/(B\log B)\to c$.
Let the oscillation tend to zero.
The result is $\frac29\int r^{-1}\,d\tau_{H_0}^{\Br}$ as the coefficient.
The canonical measure for $H$ has density $r^{-1}$ with respect to that for $H_0$ by the defining norm on the anticanonical line.
Thus \eqref{eq:mainformula} has the same form for these metrics.
This conclusion uses only the compact-product weak law, not tightness in a finer restricted topology.

\begin{corollary}[Logarithmic height law]\label{cor:log-height-law}
Fix a thin set $\Omega$.
For a continuity cylinder $\mathcal D$ in the compact projective product (with the limiting measure extended by zero), and $0\le a<b\le1/3$, one has
\[
 \lim_{B\to\infty}\frac{1}{B\log B}\#\left\{\begin{array}{l}
 P\in X(\Q)\setminus(\Theta_5\cup\Omega),\ H_0(P)\le B,\\
 P\in\mathcal D,\quad a\le \log T(P)/\log B\le b
 \end{array}\right\}
 =\frac23(b-a)\tau_{H_0}^{\Br}(\mathcal D).
\]
Here $T(P)$ is the primitive base height.
After normalization to probability measures the joint limit of the adelic coordinate and $\log T/\log B$ is the product of $\tau_{H_0}^{\Br}/\mathcal T_{\Br}$ and the uniform law on $[0,1/3]$.
The corresponding limit for $(\log T,\log R)/\log B$ is supported on $(u,1/3-u)$ with this uniform parameter $u$.
\end{corollary}
\begin{proof}
The band count is exactly the fixed-test lower-to-exact argument above, with coefficient $(2/9)\cdot3(b-a)$.
The scalar theorem gives the normalization to probability measures.
The height deficiency tends to zero in probability by that same argument, so the identity $H_0=T^3R^3$ gives the stated joint limit.
The product law on the restricted adelic space follows after the tightness proof in the next section.
\end{proof}

\section{Restricted adelic equidistribution}\label{sec:restricted}
The local measure tail established in Section~\ref{sec:comparison} does not by itself imply tightness of the rational-point counts in the restricted topology. We now supply that implication on the same controlled parents. In particular primes dividing both split coordinates must be treated even if they do not divide $abc$.
The arguments here require the scalar upper-tail proposition, the fixed-cell mean and the finite-family counting lemma proved in this paper, but not a new moving-modulus theorem or a marked-cusp estimate.

\subsection{A fixed-ternary representation bound}
\begin{lemma}[Representations by fixed ternary forms]\label{lem:ternary}
Let $Q$ range over a fixed finite family of nonsingular integral ternary forms.
For every $P\ge2$, $\eta>0$ and integer $m$ with $|m|\ll P^2$,
\[
 \#\{u\in\Z^3:\|u\|_\infty\le P,\ Q(u)=m\}\ll_{Q,\eta}P^{1+\eta}.
\]
No anisotropy, primitivity or sign restriction is needed.
\end{lemma}
\begin{proof}
A fixed rational diagonalization and clearing denominators inject the solutions into a fixed diagonal form $A r^2+B s^2+C t^2=m'$ with $ABC\ne0$, $|m'|\ll P^2$ and variables of size $O(P)$.
Fix $t$ and put $N=A(m'-Ct^2)$.
The remaining equation is $(Ar)^2-(-AB)s^2=N$. If $N=0$, there are at most two possible values of $t$, and at most $O(P)$ pairs on the binary zero locus for each of them. If $N\ne0$ and $-AB$ is a square, factor into two nonzero integers and use the divisor bound.
Otherwise $Ar+s\sqrt{-AB}$ is an algebraic integer in a fixed quadratic field of norm $N$.
The number of ideals of norm $|N|$ is at most $d(|N|)^2\ll_\eta P^{\eta/2}$ after decreasing the auxiliary exponent. In a principal ideal any two such generators differ by a unit.
The imaginary quadratic unit group is finite. In the real case the two embeddings of a possible generator have absolute values $O(P)$ and $\gg P^{-1}$, since their product is the nonzero integer $N$.
The rank-one unit group hence gives $O(1+\log P)$ possibilities in this interval, independently of the ideal.
The embedding bounds also hold if the original order is nonmaximal, since we only enlarge to the maximal order for the upper count.
Adjust the auxiliary exponent and sum over $O(P)$ values of $t$.
All transformations and constants can be chosen over the finite family.
\end{proof}

\subsection{All-prime contraction and vertex tails}
Let $\mathcal X$ be the projective model defined by the minors and cubics in Section~\ref{sec:geometry} over the integers, after excluding finitely many primes if necessary, and let $\mathcal U$ be its smooth locus over that base. At every remaining prime, $\mathcal X$ is proper and $\mathcal U(\Z_p)$ is the set of local points whose reduction lies in the smooth special fibre.
This is a compact open subset of $X(\Q_p)$ contained in $U(\Q_p)$.

Retain fixed cutoffs $\delta,L,Q,\lambda$ as in Proposition~\ref{prop:tail}, and choose $E>\max(2,L,Q)$ containing the excluded primes. On every retained base all odd $p>E$ are unit or simple split.
Use the same root parents as Section~\ref{sec:central}; the determinants of both the ternary summand and the five-variable integral form are units at every $p>E$. On a unit base the fibre reduction is smooth; on a simple split base it is relatively smooth off its vertex. If at either kind of base the pair $(w_1,w_2)$ is not zero modulo $p$, the projective image is off the contracted plane and the inverse chart is valid over $\Z_p$. It follows that an admissible rational point with no vertex mark and no contraction mark at $p$ belongs to $\mathcal U(\Z_p)$. We use this sufficient condition only; we do not need an exact description of every smooth reduction at a singular fibre.

\begin{proposition}[Uniform tail on controlled parents]\label{prop:contract}
Keep the fixed arithmetic and angular cutoffs, the height cap $T\le B^{1/(3(1+\lambda))}$, and a fixed smooth nonnegative physical weight on an annulus.
Let $K\ge E$. On the nonexceptional parents of Lemma~\ref{lem:rare}, the normalized upper limit of the number of nonzero-product primitive parameter vectors with either a simple vertex failure at some $p>K$ or $p\mid w_1,w_2$ for some $p>K$, summed over the retained bases with parent multiplicity, is
\[
 O_{\delta,L,Q,E,\lambda,\phi}(K^{-1/4}+K^{-1}).
\]
The normalization is $B\log B$. In the contraction term alone the bound is $O(K^{-1})$. In particular there is no restriction $p\mid abc$ on that term.
This is a tail bound for occurrences in the weighted region, not an assertion about an untruncated discriminant-weighted moment of all rational points.
\end{proposition}
\begin{proof}
On a base shell $X\le T<2X$, write $Y_t=B^{1/3}/T$, so $Y_t\gg X^\lambda$, and take the real basis and its inverse of size $O(X^\xi)$ from Lemma~\ref{lem:finite}.
The finitely many frozen valuations give $d\in\mathscr D$ for a fixed finite set.
The parameter equation is $Q_t(u)=dw_1w_2$ with $Q_t$ in a fixed finite family of nonsingular ternary forms and parameter box radius $P\ll X^\xi Y_t$.
The possible prime marks are of two kinds.
For a simple vertex, the exact relative density in its root parent is $(p^{-1}-p^{-4})/(1-p^{-4})\ll p^{-1}$, by Section~\ref{sec:vertices}.
For the contraction condition, at every good prime the affine zero count of the nondegenerate ternary reduction is $p^2$, and its only zero which is not primitive is the origin.
The ambient five-variable form has $p^4$ zeros.
Both assertions follow from the elementary quadratic Gauss-sum formula in odd dimension: the contributions of nonzero additive characters sum to zero, since their dependence on the multiplier is the Legendre character.
All nonzero ambient zeros are smooth.
Thus the primitive marked density and its ratio to the unmarked density are exactly
\begin{equation}\label{eq:contractratio}
 p^{-2}-p^{-4},\qquad \frac{p^{-2}-p^{-4}}{1-p^{-4}}=\frac1{p^2+1}.
\end{equation}
This holds also if $p\mid D'$; the determinant of the parent ternary form is a unit there.
The contraction mark is invariant under any change of ternary parent basis.

Fix $a_0=1/128$.
For $K<p\le Y_t^{a_0}$ apply Lemma~\ref{lem:weights} separately at each prime, retaining primitive parameter vectors, all the fixed original primitive conditions, and the annular weight.
The main terms are bounded per parent by
\[
 O\left(Y_t^3\sum_{\substack{p\mid D'\\p>K}}p^{-1}\right)
 \quad\hbox{and}\quad O\left(Y_t^3\sum_{p>K}p^{-2}\right),
\]
respectively, since the frozen finite factors and real Leray integrals in physical coordinates are uniformly bounded on the fixed region.
The second bound is $O(Y_t^3/K)$.
For the first use
\[
 \sum_{\substack{p\mid D'\\p>K}}p^{-1}\le K^{-1/4}\prod_{p\mid D'}(1+p^{-3/4}).
\]
The fixed-cell positive mean from Lemma~\ref{lem:arithmetic}(i), with the split branch weight $1+\chi_i(p)$, controls both the branch count and its product with $\prod_{p\mid D'}(1+p^{-3/4})$ by $O(X^3)$ on each retained shell.
Therefore the summed main terms are $O(B(K^{-1/4}+K^{-1}))$ per shell.
This uses fixed frozen cells, not a moving-prime average with a new modulus.

The sum of the errors in the small-prime range must allow every prime up to $Y_t^{a_0}$, not merely divisors of $D'$. Equation~\eqref{eq:centralerror} gives the bound
\[
 O\left(X^{C\xi}(1+\log X)Y_t^{5/2+\epsilon+a_0(7/2+\epsilon)}\right)
\]
per parent.
The exponent of $Y_t$ is strictly below three for sufficiently small $\epsilon$.
Since $Y_t\gg X^\lambda$, take $\xi$ small enough in terms of $\lambda$ and the fixed weight loss $C$.
Use a separate divisor-bound exponent $\eta>0$ for the $O_\eta(X^{3+\eta})$ parents, chosen after the saving from the circle-method estimate and sufficiently small to preserve that saving.
The summed bound is $O(BX^{-c})$ on the shell for some $c>0$.

For larger vertex primes $p\mid D'$ the mark is a nonzero linear congruence on the ternary parameters.
There are $O(P^3/p+P^2)$ such triples, by solving for a variable with a unit coefficient.
The nonzero product $w_1w_2$ is determined by a ternary triple and has $O_\epsilon(Y_t^\epsilon)$ signed factorizations, since its absolute value is $O(Y_t^2)$.
There are $O(1+\log X)$ possible vertex primes in this range.
Their total per parent is
\[
 O_\epsilon((1+\log X)Y_t^\epsilon(P^3Y_t^{-a_0}+P^2)).
\]
It has a power saving relative to $Y_t^3$ for sufficiently small $\xi,\epsilon$, because $Y_t\gg X^\lambda$.
This is the same one-sided vertex argument as in the lower proof, now used for an upper tail of actual points.

For larger contraction primes both binary coordinates are nonzero, so $p\ll Y_t$ and the number of possible pairs is $O((Y_t/p)^2)$.
For each such pair Lemma~\ref{lem:ternary} counts its ternary preimages by $O_\epsilon(P^{1+\epsilon})$.
Summing over these primes yields the per-parent bound
\[
 \ll_\epsilon P^{1+\epsilon}Y_t^2\sum_{p>Y_t^{a_0}}p^{-2}
 \ll_\epsilon X^{(1+\epsilon)\xi}Y_t^{3+\epsilon-a_0}.
\]
Again the saved power absorbs the parent multiplicity and yields $O(BX^{-c'})$ on the shell.
Choose the small exponents to satisfy all three requirements simultaneously, since $a_0$ and $\lambda$ are fixed positive constants.
The power-saving shell sums are $O(B)$ and the main bounds sum over $O(1+\log B)$ shells.
Finitely many bounded base shells can be treated by the same fixed-form estimates.
The result follows by dividing by $B\log B$ and taking the upper limit.
All upper bounds in the large-prime step concern nonzero products; in particular they never count a pair of zero binary coordinates as an occurrence at infinitely many primes.
\end{proof}

\begin{theorem}[Actual restricted-adelic tightness]\label{thm:tight}
For the admissible rational points of Section~\ref{sec:geometry} let
\[
 A_K(B)=\#\{P:H_0(P)\le B,\ \exists p>K\text{ with }P\notin\mathcal U(\Z_p)\}.
\]
Then
\begin{equation}\label{eq:tight}
 \lim_{K\to\infty}\limsup_{B\to\infty}\frac{A_K(B)}{B\log B}=0.
\end{equation}
The same upper bound applies after any further fixed thin deletion.
The result is qualitative; no uniformity in a moving choice of all the frozen cutoffs is claimed.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:tail}, the normalized upper limit of the count outside fixed retained cutoffs is at most a constant times
$\delta^{1/2}+L^{-\theta}+Q^{-1/8}+\lambda$, for any fixed $0<\theta<1/2$.
The rank-one remainder is $o(B\log B)$.
For fixed cutoffs choose $E$ as above and ignore exceptional parents of Lemma~\ref{lem:rare}, whose total admissible contribution is $O(B)$. On the remaining parents, for a fixed $h>0$ the part with relative physical radius less than $hY_t$ has count $O_{\delta,L,Q,E}(h^3B\log(3B)+B)$, by the shape-uniform admissible upper bound at the end of Section~\ref{sec:central} and the positive fixed-cell branch mean. If $hY_t<1$ there are no admissible points. On the complement use a fixed smooth physical majorant supported on the Euclidean annulus with radii $h/2$ and $3$, equal to one for $h\le \|z\|_2\le\sqrt5$.
This contains the required part of the cube since $\|z\|_\infty\le\|z\|_2\le\sqrt5\|z\|_\infty$.
Every counted actual primitive point is primitive in any parent representing it; using incidence multiplicity only increases the upper bound.
For $K\ge E$, any failure of smooth integrality on a retained base is covered by the vertex or contraction mark, as shown above.
Apply Proposition~\ref{prop:contract} to this majorant.
First let $B\to\infty$ with all cutoffs fixed, then $K\to\infty$, then $h\downarrow0$.
The limsup is bounded only by the original discarded-cutoff contribution.
Exhaust the latter by taking $\delta,\lambda\downarrow0$ and $L,Q\to\infty$.
This proves \eqref{eq:tight}.
Constants depending on the frozen data and on $h$ occur only before the $K$-limit, so there is no exchange of nonuniform limits.
\end{proof}

\subsection{A direct proof of the adelic closure}\label{sec:direct-closure}
The closure statement can be separated from height counting.
The following proof uses the fixed-cell mean of Section~\ref{sec:arithmetic} but not Theorem~\ref{thm:scalar} or the actual large-prime tightness estimate.

\begin{proposition}[Restricted approximation after thin deletion]\label{prop:direct-closure}
For every fixed thin set $\Omega\subset X(\Q)$,
\[
 \overline{U(\Q)\setminus(\Theta_5\cup\Omega)}^{\,\mathrm{res}}
 =U(\A_\Q)^{\Br}.
\]
\end{proposition}
\begin{proof}
The inclusion from left to right follows from reciprocity and closedness of the Brauer--Manin set.
For the reverse inclusion, fix a basic restricted neighborhood of a point in $U(\A_\Q)^{\Br}$.
Let $S$ be a finite set of places containing infinity, two, the prescribed places, and all primes at which the model or the Brauer class has not spread out.
Include the finitely many places at which the chosen adelic point is not integral. At every place of $S$, perturb the local component inside the dense chart $abcw_1w_2\ne0$, without changing its Brauer sign or leaving the required local neighborhood. At a prime added to $S$ at which smooth integrality was already required, keep the component in that open integral locus.

Enlarge $S$ by finitely many good odd primes at which local conditions exclude each constituent of $\Theta_5\cup\Omega$.
Such conditions can be chosen on the smooth unit-base chart with $w_1w_2\ne0$ by the first assertion of Lemma~\ref{lem:thin-avoidance}.
The chosen classes lift by smoothness, are integral, and have zero normalized Brauer evaluation.
These new local conditions do not change the Brauer parity.
Since $S$ contains infinity and two, the product of the raw quaternion signs at $S$ is also $+1$.

At each finite place of $S$ choose a primitive integral representative of the local base and fix sufficiently fine congruences on its nonzero entries.
Fix their exact valuations and the real sign chamber, and take a small rectangular box of positive relative side lengths around a representative of the desired real base direction.
For sufficiently large scale $X$, these are balanced boxes for the remaining positive integer factors $u_i$ in Lemma~\ref{lem:arithmetic}(i), with fixed $S$-parts $b_i$ and fixed unit congruences (the enclosing scales can be chosen comparable to $X$).
The domain of the mean already imposes joint squarefreeness outside $S$.
With $g_0=g_1=1$ its weight is zero unless every such prime dividing $D$ is split, and on that stratum it is positive.
The even frozen parity gives twice the positive Euler product in the lemma.
Thus there exists a primitive integer base $t$ satisfying all the prescribed local base conditions and having only simple split primes outside $S$ dividing $D$.
Its real projective direction approximates the desired one.
The finitely many base conditions can be made sufficiently fine in advance so that the desired local fibre neighborhoods are attainable over this base: in the chart $w_1=1$, the remaining split coordinate is the continuous function $w_2=F_t(v)$, and changes of base representative act by the corresponding scalar on $v=(x,y,z)$.

It remains to find a rational fibre point integral in the smooth locus at every prime outside $S$. We give the construction to avoid using weak approximation on the proper fibre as if it implied integrality on the open fibre.
For the fixed base $t$, choose target ternary vectors $v_s$ at all $s\in S$ in the chart $w_1=1$ whose images meet the prescribed neighborhoods. At an odd prime $p\notin S$ dividing $D$, choose a residue $v_p\in\F_p^3$ on one of the two split root hyperplanes but off their intersection.
Any integral lift has $F_t(v)\in\Z_p$ and lies in the relatively smooth nonvertex region.
Let $M$ be a positive integer supported on finite primes of $S$ such that $Mv_s\in\Z_s^3$ for those $s$.
Choose an auxiliary prime $\ell\notin S$ with $\ell\nmid D$. At this prime $F_t$ has integral coefficients and nondegenerate reduction; choose $r\in\F_\ell^3$ with $F_t(r)\ne0$ modulo $\ell$.

For a large integer $h$ seek $v=m/(M\ell^h)$ with $m\in\Z^3$. At finite places of $S$ impose congruences on $m$ to approximate $M\ell^h v_s$ to the required precision after division by $M\ell^h$.
The moduli are fixed independently of $h$, because $\ell$ is a unit there. At $p\notin S$ dividing $D$ impose $m\equiv M\ell^h v_p\pmod p$; at $\ell$ impose $m\equiv r\pmod\ell$. By the Chinese remainder theorem the combined conditions define a coset of a fixed full-rank lattice in $\Z^3$.
Choose $m$ in this coset at bounded Euclidean distance from $M\ell^h v_\infty$. As $h\to\infty$, the resulting $v$ approximates $v_\infty$ and satisfies all the finite tests.
Define the rational fibre point by $(v,1,F_t(v))$.

At primes outside $S\cup\{\ell\}$ the vector is integral, $w_1=1$, and the fibre is either smooth (unit base) or relatively smooth by the nonvertex condition just imposed. At $\ell$, $\operatorname{ord}_\ell(F_t(m))=0$. A primitive local representative of the fibre is
\[
 \left[\ell^h m/M:\ell^{2h}:F_t(m)/M^2\right].
\]
The last coordinate is a unit and the others are divisible by $\ell$ for $h\ge1$.
Its reduction is $[0:0:0:0:1]$, a smooth point of the unit-base quadric because the derivative with respect to $w_1$ is a unit.
Thus the rational point is in the smooth integral model at every prime outside $S$; the nonzero split pair also keeps it off the contracted plane in those reductions. It satisfies the prescribed neighborhoods at $S$, including the thin-set avoidance tests.
This proves the reverse inclusion.
\end{proof}

\subsection{Distribution and approximation in the restricted topology}
\begin{theorem}[Restricted-adelic equidistribution and closure]\label{thm:closure}
Let $\Omega$ be any fixed thin set.
With the scalar comparison of Theorem~\ref{thm:scalar}, the finite measures
\[
 \nu_B=\frac1{B\log B}\sum_{\substack{P\notin\Theta_5\cup\Omega\\H_0(P)\le B}}\delta_P
\]
converge weakly on the restricted adelic space $U(\A_\Q)$ to $(2/9)\tau_{H_0}^{\Br}$. In particular
\[
 \overline{U(\Q)\setminus\Omega}^{\,\mathrm{res}}=U(\A_\Q)^{\Br}.
\]
Weak approximation, in the ordinary product of finitely many local topologies, holds on $U$ even after any fixed thin deletion.
The restricted-adelic closure equality is not a claim of unrestricted strong approximation on the whole smooth adelic space.
The same distribution and closure statements hold for the fixed continuous metrics of Section~\ref{sec:comparison}, with the corresponding height and measure.
\end{theorem}
\begin{proof}
Write $\mathscr K=\prod_v X(\Q_v)$ for the compact metrizable projective product.
The scalar theorem and the fixed-test lower-to-exact argument give weak convergence on $\mathscr K$, extending the limiting measure by zero outside $U(\A_\Q)$. We justify the upgrade carefully. At all sufficiently large primes $\mathcal U(\Z_p)$ is compact open in $X(\Q_p)$: it is the inverse image under projective reduction of the smooth points of the model over $\F_p$.
For any $\varepsilon>0$, choose $K$ large using Theorem~\ref{thm:tight} so that the normalized mass of actual points failing one of these conditions beyond $K$ has limsup less than $\varepsilon$.
The corresponding limiting measure tail also tends to zero by the summable local measure estimate of Section~\ref{sec:comparison}. At the finitely many remaining places choose compact continuity subsets $C_v\subset U(\Q_v)$ whose complements have arbitrarily small limiting marginal measure.
Such subsets exhaust $U(\Q_v)$: in the compact space $X(\Q_v)$ take points of distance at least a positive radius from the closed singular set, choosing radii with zero boundary mass.
The compact-product convergence bounds the actual mass lost at these finitely many places as well. Hence
\[
 C=\prod_{v\le K} C_v\ \times\prod_{p>K}\mathcal U(\Z_p)
\]
(with $v\le K$ including the real place and all finite excluded places) is compact in the restricted topology, and both the normalized counting measures in limsup and the limiting measure assign mass $O(\varepsilon)$ to its complement.
The inclusion of $C$ in $\mathscr K$ is a homeomorphism onto a compact subset, as the restricted topology on this fixed product is the ordinary product topology.
For a bounded continuous test function on the restricted space, extend its restriction to $C$ to a bounded continuous function on $\mathscr K$ by the Tietze extension theorem (apply it separately to real and imaginary parts).
Its integrals converge on $\mathscr K$; the discarded integrals are bounded by the sup norm times $O(\varepsilon)$.
Letting $\varepsilon\downarrow0$ proves restricted weak convergence.
This reasoning also applies jointly with the logarithmic base-height variable and the discrete quaternion class, since the tightness of that discrete marginal follows from the scalar total mass and the finite-class lower bounds. No claim of a uniform full first moment for the number of bad primes is needed.

The closure equality follows independently from Proposition~\ref{prop:direct-closure}. It also follows from the distribution statement: each basic restricted neighborhood of a Brauer-compatible point has positive Brauer--Manin mass. Indeed, after enlarging its finite set of prescribed places to include the bad primes, choose small positive-measure neighborhoods preserving the local signs there; at the remaining primes restrict to the unit-or-simple-split nonvertex and noncontraction region.
Its normalized mass is $1+O(p^{-2})$, its normalized Brauer evaluation is zero, and the convergent product is positive.
The weak limit therefore gives rational points outside the specified thin deletion in the original neighborhood.

For weak approximation on finitely many local factors, prescribe a nonempty open neighborhood at each such place.
Choose points in these neighborhoods, and the rational point with base $[1:1:1]$ and fibre $[1:0:0:1:1]$ elsewhere.
That rational point has zero normalized Brauer evaluation at every place. If the finite sum is nonzero, choose a new odd prime $p$ outside the prescribed set and take a unit $c_0$ with $(-c_0/p)=-1$.
The local point with base $[p:1:c_0]$ and fibre $[1:0:0:1:1/c_0]$ is smooth and has raw Hilbert sign $-1$ by the simple-row calculation.
Its normalized sign is also $-1$ at an odd prime.
Replacing the component at this prime changes the global parity and gives a Brauer-compatible restricted adelic point.
The just-proved closure then supplies the desired rational approximation outside $\Omega$. In particular the two notions of closure must not be conflated.

Finally, for the fixed continuous metric ratio $r=H/H_0$ bounded above and below on $\mathscr K$, the tightness estimate for $H$ follows by using the natural-height budget $B/\inf r$.
The compact-projective metric transfer proved earlier then upgrades to the restricted space by exactly the same compact-set argument.
The closure is independent of the metric.
\end{proof}

The comparison with the old coefficient now follows from Corollary~\ref{cor:all-thin-main}. In particular the strict inequality holds for every thin deletion, while the precise factor of two is asserted for the specified deletion and its fixed enlargements.

\section*{Supplementary material}
The Python script \texttt{verify\_fivefold.py} reproduces the finite checks in Remarks~\ref{rem:directions} and~\ref{rem:finite-density-check}. It uses only the Python standard library.
The proofs are independent of these computations.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, revision of the exposition, and preparation of the supplementary verification script.
The author is responsible for reviewing and verifying the mathematical
statements, proofs, and references and for the content of the manuscript.
The use of AI tools does not replace the author's verification of the mathematical arguments and references.

\end{document}